\documentclass[12pt,a4paper]{article}
\usepackage[inner=34mm,outer=34mm,top=32mm,bottom=33mm,headheight=16pt,headsep=8mm,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tikz,fancyhdr}
\definecolor{ink}{RGB}{25,53,79}
\definecolor{sea}{RGB}{0,99,94}
\definecolor{rust}{RGB}{158,60,29}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Coloring hyperedges that share a face},pdfauthor={David Ganz},pdfsubject={Rosenfeld's question, matching counts and list coloring with growing uniformity},pdfkeywords={hypergraph, face, edge coloring, list chromatic index, matching, entropy, partial Steiner system}}
\pdftrailerid{}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cH}{\mathcal H}
\newcommand{\cA}{\mathcal A}

\newcommand{\cB}{\mathcal B}
\newcommand{\cF}{\mathcal F}
\newcommand{\cT}{\mathcal T}
\newcommand{\cP}{\mathcal P}

\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ch}{\chi_\ell}
\newcommand{\cf}{\chi_{\mathrm f}}
\newcommand{\vphi}{\varphi}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Ent}{\operatorname{H}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Coloring hyperedges that share a face\par}
\medskip
{\large\color{sea}Rosenfeld's question, matching counts\\ and list coloring with growing uniformity\par}
\medskip
{\large David Ganz\par}
\smallskip
December 2026
\end{center}
\begin{abstract}
Suppose each $(d-1)$-set belongs to at most $r$ edges of a
simple $d$-uniform hypergraph. How many colors are needed if two
edges sharing a $(d-1)$-set must receive different colors?
Rosenfeld proposed $r+d-1$. For all $r\ge d\ge2$ the maximum is
of order
\[
                       r+\frac{dr}{\log r}
\]
with absolute constants. The same bounds hold for fractional and
list coloring. The lower examples can be $d$-partite and have
arbitrarily large girth in the incidence graph between faces
and edges.

We count partial matchings by completing them to weighted
perfect matchings. This gives a lower bound even when
$\log r$ is proportional to $d$. For the upper bound we prove
a matching theorem in which one side must be covered and the
edge size may grow. If $\log r/d$ tends to infinity, the worst
list size is $(1+o(1))r$. If this ratio tends to $a\in(0,\infty)$,
the upper bound is $(1+o(1))r/(1-\exp(-a))$.

For partite families we obtain the order $r+dr/\log(dr)$
for all $d,r\ge2$, down to two words per coordinate line in
a Hamming graph. We also count matchings at fixed density in
nearly regular hypergraphs of small pair degree.
\end{abstract}

\medskip
\noindent\textbf{\color{ink}A counterexample in uniformity six.}
There exist families of six-element sets in which each five-element
set occurs at most $35$ times and every proper coloring uses
at least $41$ colors. The proposed bound is $40$. The incidence
girth can exceed any prescribed integer.
\clearpage
\tableofcontents

\section{The face coloring problem}\label{sec:intro}

A triangle has three sides. If a collection of triangles has at most
$r$ triangles on each side, then a given triangle has at most
$3(r-1)$ neighbors across its sides. In higher dimensions there are
two reasons to hope for a much better bound than the one obtained
by counting neighbors. When the edges are pairs, Vizing's
theorem gives at most $r+1$ colors. When each face is used at
most twice, the elementary bound $d+1$ is sharp, as shown by all
$d$-subsets of a $(d+1)$-set. Both values agree with the
expression $r+d-1$.

Rosenfeld asked whether this expression always suffices
\cite{Rosenfeld}. We show that the ratio of the answer to the
proposed bound is unbounded, including for families with no short
cycles of incidences. We also determine what happens to the
order of magnitude when the face degree grows through and beyond
the exponential scale in $d$.

\subsection{Parameters}

All sets and hypergraphs in the paper are finite. A family $\cB$
of distinct $d$-sets will also be called a system of blocks. A
\emph{face} is a $(d-1)$-subset of a block. The degree of a face
is the number of blocks containing it. The graph $G(\cB)$ has
vertex set $\cB$, with distinct vertices adjacent if their
intersection is a face. Thus it is an induced subgraph of a
Johnson graph. For integers $r\ge1$ and $d\ge2$, define
\[
 F(d,r)=\max_{\cB}\chi(G(\cB)),
\]
where the face degrees in $\cB$ are at most $r$ and the ground
set is unrestricted. Define $F_\ell$ and $F_{\mathrm f}$ by
using the list and fractional chromatic numbers respectively.
A list coloring assigns to each vertex a color in its own list
and is proper. The list chromatic number is the smallest list
size that always suffices. A fractional coloring assigns
nonnegative weights to independent sets so that the sum over
sets containing each vertex is at least one. Its cost is the
total weight, minimized to define $\cf$.

The maximum degree of $G(\cB)$ is at most $d(r-1)$, so the two
integer maxima exist. We use a supremum for fractional coloring.
A family with one common face gives a clique of size $r$.
Throughout, logarithms are natural.

\begin{main}\label{main:order}
There are absolute constants $c,C>0$ such that for all
$r\ge d\ge2$,
\begin{equation}\label{eq:order}
 c\left(r+\frac{dr}{\log r}\right)
 \le F_{\mathrm f}(d,r)\le F(d,r)\le F_\ell(d,r)
 \le C\left(r+\frac{dr}{\log r}\right).
\end{equation}
For every integer $g$ the lower bound holds even on restricting
to $d$-partite families whose incidence graph between faces and
blocks has girth greater than $g$. The same $c$ works for
every $g$.
\end{main}

Here $d$-partite means that each block uses exactly one point
from each of $d$ disjoint classes. In this case we can equally
well take words of length $d$ and ask for a coloring of a set of
words so that words differing in exactly one coordinate have
distinct colors. Every line parallel to a coordinate axis has
at most $r$ words. The alphabets are finite but can be very
large. A bound independent of their sizes is essential to the
problem.

For words the order of magnitude is $r+dr/\log(dr)$ even
when $2\le r<d$ (Theorem~\ref{thm:partite}). The distinction
from general families is essential already at $r=2$.
Corollary~\ref{cor:concrete} gives the example with $d=6$ and
$r=35$ and shows that for $d=7$ and $r=120$ even the fractional
cost can exceed $126$.

\subsection{Constants and changes of scale}

Let
\begin{equation}\label{eq:phi}
 \vphi(q)=1+\frac{1-q}{q}\log(1-q)
         =\sum_{j\ge1}\frac{q^j}{j(j+1)}
         \qquad (0<q<1).
\end{equation}
Extend $\vphi$ by continuity to zero and one. It is strictly
increasing from zero to one. For $0<a<1$ let $q(a)$ be its
inverse. Set $q(a)=1$ for $a\ge1$.

\begin{main}\label{main:scale}
Suppose $d\to\infty$ and $r\ge d$.
\begin{enumerate}
\item If $\log r=o(d)$, then
\[
 F_{\mathrm f}(d,r)\ \ge\
          (1-o(1))\frac{dr}{2\log(dr)} .
\]
If also $\log d=o(\log r)$, then
$F_\ell(d,r)\le(1+o(1))dr/\log r$.
For all $r\ge d$ we have $F_\ell(d,r)\le(1+o(1))dr/\log d$.
\item If $\log r/d\to a\in(0,\infty)$, then
\[
 \frac1{q(a)}
 \le\liminf\frac{F_{\mathrm f}(d,r)}r
 \le\limsup\frac{F_\ell(d,r)}r
 \le\frac1{1-\ee^{-a}} .
\]
\item If $\log r/d\to\infty$, then $F_\ell(d,r)=(1+o(1))r$.
\end{enumerate}
All lower estimates hold under the restrictions of
Theorem~\ref{main:order}.
\end{main}

At $r=d$ one can need $(1/4-o(1))d^2/\log d$ colors,
while lists of size $(1+o(1))d^2/\log d$ suffice.
More generally, when $r=d^{b+o(1)}$ for fixed $b\ge1$ and
$r\ge d$, the lower and upper coefficients of $dr/\log d$
given here are $1/(2(b+1))$ and $1$. The constants need not
agree. When $0<a<1$ the lower coefficient of $r$ in part 2
is strictly larger than one. In this range an argument based
only on the maximum face degree misses a positive fraction of
the required colors.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=3.1cm,y=2.0cm]
\fill[sea!7](0,0) rectangle(3,1);
\draw[->,ink] (0,0)--(3.3,0) node[right]{$a$};
\draw[->,ink] (0,0)--(0,1.43);
\draw[ink!50,dotted] (0,1)--(3.1,1);
\draw[sea,very thick,domain=0:3,samples=90] plot (\x,{1-exp(-\x)});
\draw[rust,very thick,domain=.05:.998,samples=140,variable=\t] (0,0)--plot ({1+(1-\t)*ln(1-\t)/\t},\t)--(1,1);
\draw[rust,very thick] (1,1)--(3,1);
\draw[ink] (1,0)--(1,-.035) node[below]{$1$};
\node[ink,left] at (0,1){$1$};
\node[rust,above] at (1.8,1){$q(a)$};
\node[sea,below] at (1.54,.77){$1-\ee^{-a}$};
\node[ink,above] at (0,1.39){$r/F$};
\end{tikzpicture}
\caption{At $\log r\sim ad$ the reciprocal cost $r/F$ lies
asymptotically between the two curves. The upper curve comes
from counting independent sets. The lower curve comes from
constructing colorings.}
\label{fig:limits}
\end{figure}

\subsection{Two matching questions}

Introduce a hypergraph $\cA$ on the faces by replacing each
block by the set of its $d$ faces. Two distinct edges of $\cA$
meet in at most one vertex. Such a hypergraph is called
\emph{linear}. An independent set of $G(\cB)$ is a matching in
$\cA$. We need an upper bound on the number of large matchings
before a random selection of blocks, and a way of constructing
many disjoint color classes after an arbitrary family is given.

The counting problem admits a formula involving just three
parameters. For an $s$-uniform hypergraph on $m$ vertices write
$N_j$ for the number of matchings of size $j$, $D$ for a bound
on the degrees and $\lambda$ for a bound on the number of edges
through a pair of distinct vertices. Put
\begin{equation}\label{eq:rate}
 \mathcal R_s(q,D)=
   -(1-q)\log(1-q)+\frac qs\left(\log(D/q)-(s-1)\right),
\end{equation}
with continuous endpoint conventions.

\begin{main}\label{main:count}
Fix $s\ge2$. Suppose $D\to\infty$ and $\lambda=o(D)$. For
$q=sj/m$ in any compact subinterval of $(0,1)$,
\[
               \log N_j\le m\mathcal R_s(q,D)+o(m).
\]
If all degrees are $(1+o(1))D$ the matching lower bound holds.
The error divided by $m$ tends to zero uniformly in the order
of the hypergraph under these hypotheses.
\end{main}

For the coloring problem we give a quantitative sufficient
condition in a bipartite hypergraph. Its vertices are divided
into two classes $X$ and $Y$. Each edge contains one vertex of
$X$ and $s$ distinct vertices of $Y$. We refer to vertices of
$X$ as requests and to those of $Y$ as resources. A solution
is a matching covering every request. The requests need not
exhaust the resources.

\begin{main}\label{main:cover}
Let each request have at least $L$ options, each resource
belong to at most $R$ options, and each pair of distinct
vertices belong to at most $\lambda$ options, where
$\lambda\ge1$. Write $z=R/L$ and $M=s+\log L$. For all
sufficiently large $M$ and $s\ge2$, a solution exists if
\begin{equation}\label{eq:criterion}
       z\le1-1/M,\qquad L(1-z)^s\ge \lambda M^{160}.
\end{equation}
\end{main}

The exponent $160$ is for convenience. The quantity $L(1-z)^s$
has a simple origin. A tentative assignment of one random
option to every request uses any one resource with expected
multiplicity at most $z$. If the fraction of unused resources
is $1-z$ and the $s$ tests for an option behave independently,
one would expect $L(1-z)^s$ options to remain at a request.
Section~\ref{sec:iteration} makes this heuristic into an
inequality along a sequence of partial matchings.

For list coloring an option means assigning a particular color
to one block. It uses one resource for each face, namely the
pair consisting of that face and that color. The parameter
$\lambda$ is then one. In particular no partition of a global
palette is needed. This matters for unrelated lists even when
their union is much larger than the number of blocks.

\section{Color classes, packings and related work}\label{sec:background}

\subsection{Two kinds of incidence}

Given a $d$-set $B$, write $\partial B$ for its family of
$(d-1)$-subsets. In the hypergraph
\[
                \cA(\cB)=\{\partial B:B\in\cB\}
\]
we may include unused faces as isolated vertices. If
$\partial B$ and $\partial B'$ have two different common
vertices, the union of those two faces determines both $B$
and $B'$. Thus $\cA(\cB)$ is linear. Write $\nu(\cA)$ for
the maximum size of a matching. For $\cB\ne\varnothing$,
\begin{equation}\label{eq:ratio}
 \frac{|\cB|}{\nu(\cA(\cB))}\le
 \cf(G(\cB))\le\chi(G(\cB))\le\ch(G(\cB)).
\end{equation}
For the first inequality sum the covering inequalities for a
fractional coloring over all blocks. Each unit of weight
contributes at most $\nu(\cA(\cB))$ to the sum. An ordinary
coloring gives a fractional coloring by taking each color
class with weight one. Equal lists give the last inequality.

The incidence graph in Theorem~\ref{main:order} has one
vertex for each face and one for each block, with edges given
by containment. It is the incidence graph of $\cA(\cB)$.
Even when it is a forest, the graph $G(\cB)$ can contain
cliques of order $r$. Thus large girth in the theorem is
compatible with the necessary lower bound $r$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \p/\x/\y in {a/0/0,b/2/0,c/1/1.7,d/1/-1.7,e/3/1.7}{
 \coordinate (\p) at (\x,\y);}
\fill[sea!17](a)--(b)--(c)--cycle;
\fill[ink!7](a)--(b)--(d)--cycle;
\fill[rust!13](c)--(b)--(e)--cycle;
\draw[ink](a)--(c)--(e)--(b)--(d)--cycle;
\draw[sea,very thick](a)--(b)--(c);
\foreach \p/\s in {a/left,b/right,c/above,d/below,e/above}{
 \fill[ink](\p)circle(2pt)node[\s]{$\p$};}
\begin{scope}[xshift=5.3cm]
\foreach \i/\u in {0/ad,1/bd,2/ab,3/ac,4/bc,5/be,6/ce}
 {\coordinate (v\i) at (.85*\i,1);
 \fill[ink](v\i)circle(1.9pt)node[above]{\small$\u$};}
\foreach \i/\u/\col in {1/abd/ink,3/abc/sea,5/bce/rust}{
 \coordinate (f\i) at (.85*\i,-.8);
 \foreach \j in {-1,0,1}{
 \pgfmathtruncatemacro{\num}{\i+\j}
 \draw[ink!70](f\i)--(v\num);}
 \fill[sea](f\i)circle(3pt)node[below]{\small$\u$};}
\end{scope}
\end{tikzpicture}
\caption{Three triangles and the corresponding incidence graph.
The side $ab$ is a resource shared by two triangles if they
choose the same color. The triangles $abd$ and $bce$ can both
use that color.}
\end{figure}

\subsection{Relation with edge coloring}

Vizing's bound for simple graphs \cite{Vizing} gives the case
$d=2$ of Rosenfeld's question. For $r\ge2$ its additive one
is sometimes necessary. For even $r$ use $K_{r+1}$.
For odd $r\ge3$ take $K_{r+2}$ and remove a path of two edges
and a perfect matching on the remaining $r-1$ vertices. The
result has maximum degree $r$ and more than $r(r+1)/2$ edges,
whereas one color can be used at most $(r+1)/2$ times. For
$r=2$ and arbitrary $d$ the complete family on $d+1$ points
described above gives $F_{\mathrm f}=F=F_\ell=d+1$.

The line graph of $\cA(\cB)$ is $G(\cB)$. Thus the upper
bound for large $r$ is a question about edge coloring a linear
hypergraph. The foundational work of Pippenger and Spencer
\cite{PS} establishes asymptotic equality of the chromatic
index and maximum degree in nearly regular uniform hypergraphs
with small pair degrees at fixed uniformity. Kahn's list
coloring theorem \cite{Kahn} permits bounded edge sizes and
dispenses with near regularity. Bonamy, Delcourt, Lang and
Postle \cite{BDLP} treat a local list size problem with
weighted and correspondence versions for linear hypergraphs.
For recent quantitative bounds using the nibble see Gould
and Kelly \cite{GK}. In particular the conclusion at fixed $d$
and $r\to\infty$ is already known. The dependence on $d$ is
essential here. It determines the change of scale in
Theorem~\ref{main:scale}.

The reduction to covering one side of a bipartite hypergraph
is also established practice. Delcourt and Postle \cite{DP}
give powerful matching theorems in the presence of forbidden
configurations, and explicitly treat one-sided covering.
See also Glock, Joos, Kim, K\"uhn and Lichev \cite{GJKKL}
on conflict-free matchings. Dai, Divoux and Kelly
\cite{DDK} use the bipartite formulation to count colorings.
Our use of it is quantitative in the number of resources per
option. In particular, \eqref{eq:criterion} is useful with $s$
of order $\log L$, and also when $s$ is much larger if the
ratio $R/L$ is small enough.

\subsection{Locally sparse graphs}

For polynomial $r$ above $d$, the upper bound in
Theorem~\ref{main:order} follows directly from local sparsity.
The result of Alon, Krivelevich and Sudakov \cite{AKS} would
suffice for ordinary coloring. Related fractional bounds and
estimates for random independent sets are in
Davies, de Joannis de Verclos, Kang and Pirot \cite{DJ};
we will use the following list version of Hurley and Pirot
\cite[Theorem 1]{HP}.

\begin{lem}[Local sparsity bound]\label{lem:hp}
Suppose a graph has maximum degree at most $\Delta$, and the
subgraph on every open neighborhood has average degree at most
$h$. If $\rho=\Delta/(h+1)\to\infty$, its list chromatic number
is at most $(1+o(1))\Delta/\log\rho$.
\end{lem}

Here one can use an upper bound on the maximum degree by
adjoining a disjoint star. To see the displayed asymptotic
from the vertex-dependent bound in \cite{HP}, take the auxiliary
parameter there equal to $(h+1)(\log\rho)^3$. The expression
$u/W(u/\ell)$ is increasing in $u$ by the defining identity
$W(x)\exp(W(x))=x$. Its value at zero is interpreted by
continuity. At $u=\Delta$ the denominator is
$(1+o(1))\log\rho$, by taking logarithms in this identity.
Rounding the list size changes the estimate by at most one.

\begin{prop}\label{prop:rook}
As $\min(d,r)\to\infty$,
\[
 F_\ell(d,r)\le
  (1+o(1))\frac{d(r-1)}
       {\log\big(d(r-1)/(r+d-2)\big)}.
\]
For $d$-partite systems the denominator can be replaced by
$\log d$, uniformly for $r\ge2$ as $d\to\infty$.
\end{prop}

\begin{proof}
Fix $B\in\cB$. Write a neighbor as $B-x+y$ with $x\in B$,
$y\notin B$. Two distinct neighbors are adjacent exactly
when their removed points agree or their added points agree.
There are at most $r-1$ neighbors with a particular removed
point and at most $d$ with a particular added point.
Consequently the maximum degree inside a neighborhood is at
most $r+d-3$. Apply Lemma~\ref{lem:hp} with $\Delta=d(r-1)$.

In a partite family the added point determines the part from
which the point was removed. Hence neighbors with the same
added point have the same removed point. The neighborhood
is a disjoint union of cliques of order at most $r-1$, and
we can take $h=r-2$.
\end{proof}

The second estimate will allow us to locate the order of the
answer for partite families also below $r=d$. For unrestricted
families and $r\ge d$, the denominator in the first estimate
is $\log d+O(1)$. It cannot account for the change in the
answer when $\log r$ is much larger than $\log d$.

\subsection{Counting partial designs}

A packing by $d$-sets in which a given $(d-1)$-set occurs at
most once is a partial Steiner system. The matching method
for packings goes back to R\"odl \cite{Rodl}. For enumeration
of designs and partial systems see Keevash \cite{Keevash},
and van der Hofstad, Pendavingh and van der Pol \cite{HPP}.
The entropy method for perfect matchings in hypergraphs
includes the work of Linial and Luria \cite{LL} on Steiner
triple systems and Luria \cite[Theorem 3.1]{Luria} on regular
hypergraphs. Kwan, Safavi and Wang \cite{KSW} obtain entropy
estimates in the Dirac setting.

One feature of our problem is that a count with a $1+o(1)$
relative error in its \emph{logarithm} can lose the entire
coloring lower bound. Sampling cancels the leading entropy
term exactly. We need an additive error $o(m)$ for the
logarithm with $s$ fixed. The cost of leaving a
given proportion of vertices uncovered will then determine
which matchings survive. We give a weighted completion proof
for general hosts and a second proof using only the structure
of faces. The latter avoids adding vertices.

Related work on counts in regular hypergraphs includes
Bennett and Frieze \cite{BF}, Gupta \cite{Gupta} and Lee
\cite{Lee2}. Lee obtains a finer correction to the partition
function in a range including regular linear hypergraphs with
degree polynomial in their order. The application to average
vacancy below is uniform in the order and gives a weaker
power than the sharp rate in that range. No pointwise
vacancy assertion is possible in general \cite{Lee1}.
We compare the estimates in Section~\ref{sec:vacancy}.

\section{Weighted perfect matchings}\label{sec:perfect}

The entropy argument in this section uses random priorities at
vertices. For linear hypergraphs all false candidates at a
vertex have the same conditional probability of surviving the
exposure. We will need an extension in which two edges can meet
at several vertices. A local bound on the weights of the
exceptional candidates at each vertex is unnecessary. A bound
on their total weight will suffice.

\subsection{An entropy inequality}

We recall the entropy facts we use. If $X$ has probabilities
$p_i$ on a finite set, then
$\Ent(X)=\sum_{p_i>0}p_i\log(1/p_i)$. For numbers $w_i>0$,
\begin{equation}\label{eq:entropy}
       \Ent(X)+\E\log w_X\le\log\sum_i w_i .
\end{equation}
Indeed the left side is $\E\log(w_X/p_X)$, so the assertion
follows by concavity. Equality holds if $p_i$ is proportional
to $w_i$ throughout the set. This applies also after conditioning
and with any superset of the possible outcomes on the right.

Conditional entropies are averages of entropies of conditional
distributions. The chain rule follows by factoring a joint
probability into conditional probabilities in any fixed order
and taking the expected negative logarithm. We will sometimes
use an order sampled independently of the variables. Conditioning
on this order does not change the joint entropy. Concavity of
$-t\log t$ gives the usual fact that further conditioning can
only decrease conditional entropy on average. See Radhakrishnan
\cite{Radh} for applications of these principles in combinatorics.

Let $\cH$ be $s$-uniform on $m$ vertices. Assign a positive
weight $w_e$ to each edge. We call the weighting feasible when
\begin{equation}\label{eq:capacity}
                \sum_{e\ni v} w_e\le1
                            \qquad\text{for all }v.
\end{equation}
For distinct vertices $u,v$ let
$w(u,v)=\sum_{e\supseteq\{u,v\}}w_e$, and suppose
$w(u,v)\le\xi$. A perfect matching covers every vertex.
Write
\[
       Z_*=\sum_{\mathcal P\ {\rm perfect}}\prod_{e\in\mathcal P}w_e .
\]
When no perfect matching exists the following bound holds with
$\log 0=-\infty$.

\begin{lem}[Weighted perfect matching bound]\label{lem:perfect}
For $s\ge2$ and a feasible weighting,
\begin{equation}\label{eq:perfect}
 \log Z_*\le\frac ms\int_0^1
       \log\left(y^{s-1}+\binom{s}{2}\xi\right)\dd y .
\end{equation}
More generally the same bound holds for
$\Ent(\cP)+\E\sum_{e\in\cP}\log w_e$ under \emph{any}
law on perfect matchings.
\end{lem}

\begin{proof}
Let $\cP$ be such a matching and write $P_v$ for the member
through $v$. Independently sample priorities $X_v$, uniform
on $[0,1]$, and inspect the vertices in decreasing priority.
Ties have probability zero. At each inspected vertex record
$P_v$. Given the priorities, this record determines the matching
and is determined by it.

When $v$ already belongs to an exposed edge, the corresponding
conditional entropy is zero. Otherwise let $W_v$ be the sum
of weights of edges at $v$ disjoint from all edges exposed
earlier. This is positive since $P_v$ is available. The event
$A_v$ that $v$ is first in $P_v$ is known from the history
when $v$ is inspected. Applying \eqref{eq:entropy} on that
event and summing the chain rule gives
\begin{equation}\label{eq:priority}
 \Ent(\cP)+\E\sum_{e\in\cP}\log w_e
               \le\sum_v \E[\one_{A_v}\log W_v].
\end{equation}
We set $W_v=1$ off $A_v$. Each matching edge has contributed
one log weight, at its first vertex.

For a fixed matching $P$, call $e$ exceptional if it meets some
member of $P$ in two or more vertices. This includes the
members of $P$ themselves. Write
\[
          b_v(P)=\sum_{\substack{e\ni v\\e\ {\rm exceptional}}}w_e .
\]
There are $m/s$ members of $P$, each supplying $\binom s2$
pairs, so
\begin{equation}\label{eq:badweight}
           \sum_v b_v(P)\le m\binom s2\xi .
\end{equation}
Indeed each exceptional edge is counted $s$ times on the left
and is counted at least once in the sum of pair weights before
multiplication by $s$.

Condition on $\cP=P$ and $X_v=x$. The probability of $A_v$
is $x^{s-1}$. Given also $A_v$, any nonexceptional edge at
$v$ needs $s-1$ other members of $P$ to remain unexposed.
They are distinct, disjoint from $P_v$ and each has $s$
independent priorities. Thus its probability of availability
is $x^{s(s-1)}$. By \eqref{eq:capacity} the conditional
expectation of $W_v$ is at most
\[
                        b_v(P)+x^{s(s-1)} .
\]
No independence between different alternative edges is used.
Concavity of the logarithm, integration over $x$, and the
substitution $y=x^s$ bound the right side of
\eqref{eq:priority} by
\[
             \frac1s\E\sum_v\int_0^1
                         \log(b_v(\cP)+y^{s-1})\dd y.
\]
Apply concavity again over vertices and use
\eqref{eq:badweight}. Taking the law proportional to the
product of the weights proves the bound on $Z_*$.
\end{proof}

The order of conditioning in this argument matters. The chain
rule and the comparison with the weighted distribution use
only the exposed history. The matching is fixed later to
compute an expectation over priorities. Conditioning on the
whole matching in the first comparison would give no counting
information.

\subsection{The integral error}

For $a>0$ write
\[
                  J_s(a)=\int_0^1\log(1+a/y^{s-1})\dd y .
\]
Since $\int_0^1\log y\dd y=-1$, the right side of
\eqref{eq:perfect} is
\[
             \frac ms\left(-(s-1)+J_s\left(\binom s2\xi\right)\right).
\]

\begin{lem}\label{lem:int}
If $0<a\le1$, then
\[
 J_2(a)\le a(2+\log(1/a)),\qquad
 J_s(a)\le(s+1)a^{1/(s-1)}\quad(s\ge3).
\]
For every fixed $s\ge2$ we also have
$J_s(a)=O_s(a^{1/s})$ in this range.
\end{lem}
\begin{proof}
Integrating directly gives
$J_2(a)=(1+a)\log(1+a)-a\log a$.
For $s\ge3$ set $y=a^{1/(s-1)}t$ and extend the interval of
integration in $t$ to infinity. On $[0,1]$ the integrand is
at most $\log 2-(s-1)\log t$. On $[1,\infty)$ it is at most
$t^{1-s}$. Adding the integrals gives the claim. The final
bound follows also for $s=2$ since $\sqrt a\log(1/a)$ is
bounded.
\end{proof}

For example, if the unweighted degree is at most $D$ and
the pair degree at most $\lambda$, putting $w_e=1/D$ bounds
the number of perfect matchings by
\[
 \left(D\exp\left(1-s+
                J_s\left(\binom s2\lambda/D\right)\right)\right)^{m/s}.
\]
For fixed $s$ this recovers the leading constant of the
perfect matching entropy bound when $\lambda/D$ tends to
zero. The next step requires nonconstant weights, even for a
regular unweighted host.

\section{Completing a partial matching}\label{sec:completion}

\subsection{Private classes of additional vertices}

Take a matching of size $j$ on $m$ vertices and put
\[
                 q=sj/m,\qquad u=m-sj.
\]
Assume for now $0<q<1$. Introduce $s-1$ disjoint classes
$U_1,\ldots,U_{s-1}$ of $u$ new vertices each, and all
edges consisting of one old vertex and one vertex from each
new class. Keep the old edges. A perfect matching of the
enlarged hypergraph contains exactly $u$ new edges.
Its old edges must therefore form a matching of size $j$.
Conversely every matching of size $j$ extends in exactly
$(u!)^{s-1}$ ways, by independently identifying its uncovered
vertices with each new class.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.91cm,y=.84cm]
\foreach \x in {1,...,9}{
 \fill[ink](\x,0)circle(2.4pt);}
\draw[sea,very thick,rounded corners] (.74,-.26)rectangle(3.26,.26);
\draw[sea,very thick,rounded corners] (5.74,-.26)rectangle(8.26,.26);
\foreach \i/\a/\b in {4/2/1,5/1/3,9/3/2}{
 \draw[rust,thick] (\i,0)--({2*\a+1},-1.35)--({2*\b+1},-2.7);}
\foreach \i in {1,2,3}{
 \fill[ink]({2*\i+1},-1.35)circle(2.5pt);
 \fill[ink]({2*\i+1},-2.7)circle(2.5pt);}
\node[ink,left] at (.6,0){old};
\node[ink,left] at (.6,-1.35){$U_1$};
\node[ink,left] at (.6,-2.7){$U_2$};
\end{tikzpicture}
\caption{Completion for $s=3$. Two old edges cover six
vertices. The remaining three vertices are put in bijection
with each of two new classes. Intersections of the drawn
segments away from the dots play no role.}
\end{figure}

Suppose the old degrees are at most $D$. Give old edges
weight $q/D$ and new edges weight $1/(mu^{s-2})$. Then an
old vertex gets weight at most
$q+u/m=1$, and a new vertex gets weight one. Two old
vertices have pair weight at most $q\lambda/D$. An old
and a new vertex have pair weight $1/m$. Two new vertices
in different classes have pair weight $1/u$, and two in
the same class have pair weight zero. For $s=2$ there is
only one new class. In all cases we can take
\begin{equation}\label{eq:xi}
                 \xi=\max\{q\lambda/D,1/u\}.
\end{equation}
The total weight of perfect matchings is exactly
\begin{equation}\label{eq:lift}
              N_j(q/D)^j (u!)^{s-1}(mu^{s-2})^{-u}.
\end{equation}

\begin{prop}[Finite upper estimate]\label{prop:finite}
For $0<q<1$,
\[
 \log N_j
 \le m\mathcal R_s(q,D)
       +\frac{m+(s-1)u}{s}J_s\left(\binom s2\xi\right)
\]
with \eqref{eq:xi}. When $q=1$ the estimate holds with
$u=0$ and $\xi=\lambda/D$.
\end{prop}
\begin{proof}
Apply Lemma~\ref{lem:perfect} on $m+(s-1)u$ vertices to
\eqref{eq:lift}. Use $\log(u!)\ge u\log u-u$, obtained by
integrating $\log x$. The terms outside the error become
\begin{align*}
 &j\log(D/q)+u\log m-u\log u
       +(s-1)u-\frac{s-1}s(m+(s-1)u)\\
 &\hspace{12mm}=j\log(D/q)-u\log(u/m)-(s-1)j .
\end{align*}
This is exactly $m\mathcal R_s(q,D)$. For $q=1$ the
perfect matching estimate applies directly.
\end{proof}

The term $1/u$ in \eqref{eq:xi} arises solely from the added
vertices. We can eliminate it by using several copies of the
problem before introducing those vertices.

\begin{cor}\label{cor:uniform}
For $0\le q\le1$,
\begin{equation}\label{eq:uppercount}
         \log N_j\le m\mathcal R_s(q,D)
                     +m J_s\left(\binom s2\lambda/D\right).
\end{equation}
We take $J_s(0)=0$.
\end{cor}
\begin{proof}
For $0<q<1$, the disjoint union of $b$ identical hosts has
at least $N_j^b$ matchings of size $bj$. The degree and pair
bounds are unchanged. In Proposition~\ref{prop:finite} the
new uncovered size is $bu$. Divide by $b$ and let $b$ tend
to infinity. The function $J_s$ is continuous by
Lemma~\ref{lem:int} at zero and by integration on compact
positive intervals elsewhere. Finally $(m+(s-1)u)/s\le m$.
At $q=0$ the count is one, and at $q=1$ use the proposition.
\end{proof}

In particular this proves the upper half of
Theorem~\ref{main:count}. The estimate also controls all
sizes in a single host with the same error term. That
uniformity will be useful when summing over sizes.

\subsection{Prescribing an average distribution on the edges}

The completion works with more general data. Let $X$ be
a random matching of fixed size $j$ with
$x_e=\Prob(e\in X)$ and $\sum_{e\ni v}x_e=q$ at every
vertex. If the largest pair sum of the $x_e$ is $\xi_0$,
then
\begin{equation}\label{eq:flatentropy}
 \Ent(X)\le \sum_{e:x_e>0}x_e\log(1/x_e)
        -u\log(u/m)-(s-1)j
        +m J_s\left(\binom s2\xi_0\right).
\end{equation}
To see this, use the weights $x_e$ on the support of the old
edges, extend uniformly given $X$, and apply the second
assertion of Lemma~\ref{lem:perfect}. The conditional entropy
of the extension is $(s-1)\log(u!)$. Independent repetition
before extension removes $1/u$ as above. The endpoint of
perfect coverage uses the original lemma, and zero coverage
is immediate.

The equality of the vertex sums can also be removed. This
leads to a useful entropy loss for unequal coverage.

\section{An entropy bound with individual marginals}\label{sec:marginals}

Let $X$ have any law on matchings, possibly of different
sizes. Put
\[
 x_e=\Prob(e\in X),\qquad b_v=1-\sum_{e\ni v}x_e,\qquad
 \xi_x=\max_{v\ne w}\sum_{e\supseteq\{v,w\}} x_e.
\]
Set $0\log0=0$. Define the functional
\begin{equation}\label{eq:functional}
 \mathcal S(x)=\sum_e x_e\log(1/x_e)
           +\sum_v b_v\log(1/b_v)-(s-1)\sum_e x_e .
\end{equation}
It depends on the individual edge and vertex probabilities
only. There is no independence assumption.

\begin{thm}\label{thm:marginals}
For every such matching law in an $s$-uniform hypergraph,
\begin{equation}\label{eq:marginalentropy}
        \Ent(X)\le\mathcal S(x)+m J_s\left(\binom s2\xi_x\right).
\end{equation}
\end{thm}

\begin{proof}
First suppose the size is fixed. Use old weights $x_e$ and
weight $b_v/u^{s-1}$ on each new edge through the old vertex
$v$. Drop edges of weight zero. Such edges are absent with
probability one from a uniform completion of $X$, because
$b_v=0$ means that $v$ is always covered. The weight sum is
one at every vertex by $\sum_v b_v=u$. The old-new pair
weights are $b_v/u$, and the new-new pair weights are at
most $1/u$.

Write $X^+$ for the completion. Its entropy and expected log
weight are
\begin{align*}
 \Ent(X^+)&=\Ent(X)+(s-1)\log(u!),\\
 \E\log\wt(X^+)&=\sum_e x_e\log x_e+\sum_v b_v\log b_v
                           -(s-1)u\log u .
\end{align*}
Now apply Lemma~\ref{lem:perfect}, bound the factorial
as before and use the independent copy argument. This
gives \eqref{eq:marginalentropy} for $u>0$. If $u=0$, use
the original hypergraph with weights $x_e$.

To pass to an arbitrary law, first suppose the probabilities
$\pi_P=\Prob(X=P)$ are rational. Take $h$ disjoint copies,
where $h\pi_P$ is integral for every $P$. Assign the matchings
to the copies uniformly among all sequences with exactly
$h\pi_P$ entries equal to $P$. The total size is now
deterministic. Each copy has the original marginals, giving
the same $\xi_x$ and the functional $h\mathcal S(x)$. The
entropy is
\[
                    \log\frac{h!}{\prod_P(h\pi_P)!}.
\]
Dividing by $h$ and letting $h$ grow through multiples of
the common denominator gives $\Ent(X)$ by the integral
estimate $\log(t!)=t\log t-t+O(\log(t+1))$ for $t\ge1$.
This proves the claim for rational laws. The simplex of
laws is finite dimensional, and both sides are continuous,
so approximation proves the general case.
\end{proof}

The largest pair sum in this statement is for the law itself.
A uniform law on matchings of one size need not have uniform
marginals in a regular host. Thus Theorem~\ref{thm:marginals}
alone would not immediately give \eqref{eq:uppercount}.

\subsection{How much does unequal coverage cost?}

Suppose the degrees of the host are bounded by $D$. Let
$q=s\E|X|/m$. One can keep the coverage term in
\eqref{eq:functional} while using only the degree bound for
the old edges. We give the details since the two sets of
weights must share the same unit capacity at an old vertex.

\begin{prop}\label{prop:stability}
Assume $0<q<1$. For $0<\theta<1$, set
\[
 I_E=\sum_e x_e\log\frac{x_e}{q/D},\qquad
 I_V=\sum_v b_v\log\frac{b_v}{1-q}.
\]
If the pair degrees are at most $\lambda$, then
\begin{align}
 \Ent(X)\le{}&m\mathcal R_s(q,D)-\theta(I_E+I_V)
 \nonumber\\
 &{}+m J_s\left(\binom s2(q\lambda/D)^{1-\theta}\right).
 \label{eq:stab}
\end{align}
Both losses are nonnegative.
\end{prop}

\begin{proof}
The nonnegativity of $I_V$ follows from convexity. For $I_E$,
the comparison measure of mass $q/D$ at each edge has
total mass at most $\sum_e x_e=mq/s$. The log-sum inequality,
or \eqref{eq:entropy} after normalization, gives $I_E\ge0$.

Suppose first that the size is fixed and put
\[
 w_e=x_e^\theta(q/D)^{1-\theta},\qquad
 c_v=\theta b_v+(1-\theta)(1-q).
\]
By H\"older's inequality and the weighted arithmetic and
geometric mean inequality,
\[
       \sum_{e\ni v} w_e
       \le (1-b_v)^\theta q^{1-\theta}
       \le 1-c_v .
\]
On a pair of vertices H\"older gives the bound
$(q\lambda/D)^{1-\theta}$, since $\xi_x\le1$. Use
$c_v/u^{s-1}$ for new edges through $v$. We have
$\sum c_v=u$, as required for feasibility. The old-edge
contribution to the expected log weight is now
\[
              \frac{mq}{s}\log(q/D)+\theta I_E.
\]
In the new-edge contribution, concavity gives
\[
           \sum_v b_v\log c_v
             \ge m(1-q)\log(1-q)+\theta I_V .
\]
The calculation of Theorem~\ref{thm:marginals} gives the
result, including removal of $1/u$ by repetition. To drop
the fixed size assumption use the same rational type
construction. The mean $q$ and pair bound are preserved
on passing from each rational law to its type on disjoint
copies. Take limits as before.
\end{proof}

For orientation, there is also the inequality
\begin{equation}\label{eq:logsum}
 sI_E\ge\sum_v(1-b_v)\log\frac{1-b_v}{q}.
\end{equation}
Apply the log-sum inequality at each vertex, where the
comparison mass is at most $q$, and add. A large variation
in vertex coverage already forces a loss in edge entropy.

\begin{cor}[Marginals near the maximum]\label{cor:marg}
Fix $s$ and let $\lambda/D\to0$ with $q$ bounded away
from zero and one. If $\Ent(X)\ge m\mathcal R_s(q,D)-o(m)$,
then
\[
 \sum_e|x_e-q/D|=o(m),\qquad
 \sum_v |b_v-(1-q)|=o(m).
\]
Moreover $|\cH|=(1+o(1))mD/s$, where $|\cH|$ counts edges.
\end{cor}

\begin{proof}
Take $\theta=1/2$ in \eqref{eq:stab}. We obtain
$I_E+I_V=o(m)$. The inequalities
\[
 a\log(a/b)-a+b\ge(\sqrt a-\sqrt b)^2
          \quad(a\ge0,\ b>0)
\]
follow from $u\log u-u+1\ge0$ with $u=\sqrt{a/b}$.
Summing the displayed inequalities for the two comparisons
bounds both sums of squared root differences by $o(m)$.
The comparison mass on edges is at most the actual mass.
Cauchy--Schwarz applied after factoring $a-b$ gives the
two assertions about absolute differences. The first implies
$|\,mq/s-|\cH|q/D\,|=o(m)$, which proves the last assertion.
\end{proof}

Thus a uniform matching at a given interior density in a
nearly regular host of small pair degree has asymptotically
uniform marginals in this averaged sense, once we prove the
lower estimate for its entropy. This is a statement about
most incidences. Prescribing the behavior at a single vertex
would require a different argument.

\section{Counting by the random greedy process}\label{sec:greedy}

The preceding bounds do not tell us how many packings actually
exist. For this purpose we analyze a random matching which
repeatedly takes a uniformly chosen remaining edge and deletes
its vertices. The method is related to the random greedy
estimates of Bennett and Bohman \cite{BB} and the counting
argument of Bennett and Frieze \cite{BF}. The important point
for us is to allow the number of vertices to be arbitrarily
large relative to the degree. A union bound requiring every
vertex to follow a trajectory would introduce a dependence
on this number. Instead we estimate a sum of squared errors.

\subsection{One deletion}

Fix the uniformity $s\ge2$. Take an initial hypergraph with
$m$ vertices, maximum degree at most $D$ and pair degrees
at most $\lambda$, where $1\le\lambda\le D$. We may assume it
has an edge. At step $i$ the number of remaining vertices is
$n=m-si$. Isolated vertices are retained. Put
\[
      u_i=1-si/m,\qquad h_i=D u_i^{s-1}.
\]
Let $d_v$ denote the current degree of a remaining vertex,
$T$ the number of remaining edges, and define
\begin{equation}\label{eq:potential}
        \delta_v=d_v-h_i,\qquad S_i=\sum_v\delta_v^2 .
\end{equation}
These quantities are measured just before the next choice.
In particular $sT=nh_i+\sum_v\delta_v$. At a state with
\begin{equation}\label{eq:good}
          n\ge2s,\qquad S_i\le nh_i^2/4
\end{equation}
we have $nh_i/(2s)\le T\le 3nh_i/(2s)$.
Conditional expectations below are given the current history.

\begin{lem}\label{lem:drift}
There is a constant $C_s$ such that at any state
satisfying \eqref{eq:good},
\begin{equation}\label{eq:drift}
      \E_i S_{i+1}\le
          \left(1+\frac{C_s}{n}\right)S_i+C_s\lambda D .
\end{equation}
\end{lem}
\begin{proof}
Write $h=h_i$ and $a=h_i-h_{i+1}$. By the binomial formula
\[
        a=\frac{s(s-1)h}{n}+O_s(h/n^2),
          \qquad 0\le a\le C_s h/n .
\]
The letter $C_s$ may increase. Let $B$ be the chosen edge
and $L_v$ the number of edges through $v$ lost in this
deletion if $v\notin B$. Put $L_v=0$ if $v\in B$. We have
\[
       0\le L_v\le s\lambda,\qquad
                  \sum_v L_v\le s^2D .
\]
Indeed each lost edge meets $B$, so at most $sD$ edges can
be lost. For a surviving $v$ use the pair degree bound with
each vertex of $B$. Expanding the square gives
\begin{align}
 \E_i S_{i+1}\le S_i
  +2\sum_v \delta_v\left(a(1-d_v/T)-\E_i L_v\right)
  + O_s(\lambda D).
 \label{eq:expandS}
\end{align}
We discarded the nonpositive cost of deleting the old
squared errors at vertices of $B$. The new squared increments
are bounded by $2na^2+2\sum_v L_v^2$. For the first term,
\eqref{eq:good} and summation of the pair degrees give
$h/2\le sT/n\le(n-1)\lambda/(s-1)$, so $na^2=O_s(\lambda D)$.

To estimate the linear term, fix a current edge $e$ through
$v$. There are
\[
          \sum_{w\in e\setminus\{v\}}d_w+O_s(\lambda)
\]
choices of $B$ meeting $e$ and avoiding $v$. The error
accounts for two counted vertices of $e$, or for a counted
vertex together with $v$. Thus
\begin{equation}\label{eq:loss}
 T\E_i L_v=(s-1)h d_v+
       \sum_{e\ni v}\sum_{w\in e\setminus\{v\}}\delta_w
                         +O_s(\lambda d_v).
\end{equation}
The error in the sum in \eqref{eq:expandS} from this last
term is at most $O_s(\lambda D)$ since $|\delta_v|\le D$
and $\sum d_v=sT$. The same is true for
$a\sum_v|\delta_v|d_v/T$, using $a=O_s(\lambda)$.

We compare the first term of \eqref{eq:loss} to $a$.
With $\bar\delta=n^{-1}\sum_v\delta_v$ we have
\[
 \left|a-\frac{(s-1)h^2}{T}\right|
   \le C_s\left(\frac{h}{n^2}+\frac{|\bar\delta|}{n}\right),
\]
since $T=n(h+\bar\delta)/s$ and $|\bar\delta|\le h/2$.
After multiplication by $|\sum_v\delta_v|$, the bound is
$O_s(\lambda D+S_i/n)$. Here we used
$|\sum_v\delta_v|\le nD$ for the first part and
$n\bar\delta^2\le S_i$ for the second.
The remaining diagonal contribution
$-(s-1)h\sum_v\delta_v^2/T$ has favorable sign.

It remains to bound from below the sum
\[
               \sum_e\sum_{v,w\in e,\ v\ne w}\delta_v\delta_w .
\]
Only pairs of opposite signs need attention. Write
$\delta_v>0>\delta_w$. If $\delta_v\le h$, use
$|\delta_v\delta_w|\le(\delta_v^2+\delta_w^2)/2$.
Both degrees are at most $2h$, so the sum of these costs
is at most $C_s h S_i$. If $\delta_v>h$, then
$|\delta_v\delta_w|\le h\delta_v$. Now $d_v\le2\delta_v$,
so summing first over the edges at $v$ costs at most
$2(s-1)h\delta_v^2$. Counting both orders still gives
$O_s(h S_i)$. After division by $T$ this is $O_s(S_i/n)$.
This last split ensures that no factor $D/h$ enters the drift.
Substitution in \eqref{eq:expandS} completes the proof.
\end{proof}

\subsection{A uniform window}

Put
\begin{equation}\label{eq:rho}
              \rho=\lambda/D+S_0/(mD^2).
\end{equation}
If $D$ is the actual maximum then $(s-1)D\le(m-1)\lambda$.
Even if it is only an upper bound, $\rho\to0$ implies some
degree is at least $D/2$ for small $\rho$, so $1/m=O_s(\rho)$.

\begin{prop}\label{prop:track}
There exists $\gamma=\gamma_s>0$ such that for all sufficiently
small $\rho$ the greedy process, with probability at least
$1-O_s(\sqrt\rho)$, reaches every step with $u_i\ge\rho^\gamma$
and satisfies throughout these steps
\begin{equation}\label{eq:track}
     (1-\rho^\gamma)\frac{mD}{s}u_i^s
         \le T_i\le (1+\rho^\gamma)\frac{mD}{s}u_i^s .
\end{equation}
\end{prop}
\begin{proof}
Let $j$ be the last index in this range. Stop at the first
$i\le j$ where $S_i>\rho^{2\gamma}mD^2 u_i^{2s-1}$,
or at $j$ if there is no earlier violation. Freeze the
potential at its stopped value. Take $\gamma<1/4$ and $\rho$
small enough that $m\rho^\gamma\ge2s$ and
$\rho^{2\gamma}\le1/4$. Every step taken before stopping
then satisfies \eqref{eq:good} and has an edge available.
The stopped potential obeys \eqref{eq:drift} also after it
is frozen. Iteration gives
\[
 \E S_{\rm stop}\le
 \left(S_0+C_s m\lambda D\right)
       \prod_{i<j}(1+C_s/(m-si))
 \le C'_s mD^2\rho\, u_j^{-C'_s}.
\]
The product bound follows by summing the increasing function
$1/(m-sx)$ under its integral up to $j$. A violation implies
$S_{\rm stop}>\rho^{2\gamma}mD^2u_j^{2s-1}$.
Choose $\gamma$ so small that
$\gamma(2+C'_s+2s-1)<1/2$. Markov's inequality makes
the violation probability $O_s(\sqrt\rho)$.
On the remaining event, Cauchy--Schwarz gives
$|\sum_v\delta_v|\le \rho^\gamma n h_i$, which proves
\eqref{eq:track}.
\end{proof}

\subsection{Counting paths of the process}

\begin{thm}\label{thm:lowercount}
For all sufficiently small $\rho$ in \eqref{eq:rho} and
$q=sj/m\le1-\rho^\gamma$,
\[
             \log N_j\ge m\mathcal R_s(q,D)
                             -O_s(m\rho^\gamma+\log(m+1)).
\]
\end{thm}
\begin{proof}
For $j=0$ this is immediate. A specified ordered sequence
of $j$ disjoint edges on which \eqref{eq:track} holds up
to the last choice has probability at most
\[
                  \prod_{i=0}^{j-1}
                     \left((1-\rho^\gamma)
                         \frac{mD}{s}u_i^s\right)^{-1}.
\]
The probability of following such a sequence is at least
$1/2$ when summed over the admissible sequences. Each matching
has at most $j!$ orders. Therefore
\[
 \log N_j\ge j\log(mD/s)-\log(j!)
     +s\sum_{i<j}\log(1-si/m)-O_s(1+m\rho^\gamma).
\]
For the decreasing integrand, the sum multiplied by $s$ is
at least
\[
       m\int_0^q\log(1-t)\dd t
          =m\big(-q-(1-q)\log(1-q)\big).
\]
The integral estimate for the factorial now gives the
asserted expression since $j=mq/s$.
\end{proof}

If all degrees are $(1+o(1))D$ and $\lambda=o(D)$ then
$\rho=o(1)$. Should some degrees exceed the chosen asymptotic
value $D$, replace it by the maximum, changing the rate by
$o(1)$. Theorem~\ref{thm:lowercount} and
Corollary~\ref{cor:uniform} prove Theorem~\ref{main:count}.
The lower estimate is uniform up to a vanishing uncovered
fraction. Perfect matchings can fail for divisibility reasons
even in regular hosts, so the endpoint is excluded.

\section{Random matchings with no restriction on the order}\label{sec:vacancy}

The counting estimates yield two different conclusions about
a matching sampled from a regular hypergraph. At fixed coverage
they determine the mean edge probabilities up to a small total
error. When the size itself is random they bound the expected
uncovered fraction by a negative power of the degree in a
linear hypergraph. We include these consequences to specify
the precision of the enumeration used in the coloring argument.

\subsection{The partition function}

Suppose $\cH$ is $D$-regular and $s$-uniform on $m$ vertices.
Let $\lambda\ge1$ bound its pair degrees, and put $\rho=\lambda/D$.
For $z>0$ let
\[
     Z(z)=\sum_j N_j z^j,\qquad
     \Prob_z(X=P)=z^{|P|}/Z(z).
\]
Write $Q=s|X|/m$ for the random covered fraction. We use
$s$ fixed in this section. The dependence on the number of
vertices will be explicit.

For $b>0$ put
\[
 f_b(q)=-(1-q)\log(1-q)+\frac qs(\log(b/q)-(s-1)).
\]
Thus $f_{zD}(q)=\mathcal R_s(q,D)+(q/s)\log z$.
The derivative and second derivative in the open interval are
\begin{equation}\label{eq:deriv}
 f_b'(q)=\log(1-q)+\frac1s\log(b/q),\qquad
 f_b''(q)=-\frac1{1-q}-\frac1{sq}.
\end{equation}
In particular $f_b$ has a unique maximizer $q_b\in(0,1)$
given by $q_b=b(1-q_b)^s$.

\begin{prop}\label{prop:pressure}
For every fixed $A>0$ there exists $\eta_s>0$ such that
uniformly when $\rho$ is sufficiently small and
$\rho^A\le zD\le\rho^{-A}$,
\begin{align}
 \left|m^{-1}\log Z(z)- f_{zD}(q_{zD})\right|
                  &\le C_{s,A}\rho^{\eta_s},\label{eq:pressure}\\
 \E_z|Q-q_{zD}| &\le C_{s,A}\rho^{\eta_s/2}.\label{eq:mean}
\end{align}
\end{prop}

\begin{proof}
For any law of the size, its entropy is at most $\log(m+1)$.
Using the chain rule for the law of $X$ and \eqref{eq:uppercount},
\begin{align*}
 \log Z(z)
   &=\Ent(X)+\E_z |X|\log z\\
   &\le \log(m+1)+m\E_z f_{zD}(Q)
                       +mJ_s\left(\binom s2\rho\right).
\end{align*}
This holds also when some sizes have zero count, since those
sizes carry zero probability. Regularity implies
$m\ge1+(s-1)/\rho$. Thus
$\log(m+1)/m=O_s(\rho\log(1/\rho))$ for small $\rho$,
and Lemma~\ref{lem:int} bounds the other error.

For the reverse inequality choose the largest grid point
$q=sj/m$ no greater than $\min(q_{zD},1-\rho^\gamma)$,
where $\gamma$ is from Proposition~\ref{prop:track}. Its
distance to $q_{zD}$ is at most $\rho^\gamma+s/m$.
The modulus of continuity of $-x\log x$ on $[0,1]$ at
distance $h\le1/2$ is at most $h(2+\log(1/h))$ by integrating
the derivative. Hence
\[
            f_{zD}(q_{zD})-f_{zD}(q)
                    =O_{s,A}(\rho^\gamma\log(1/\rho)).
\]
Keep just the $j$th term of $Z(z)$ and use
Theorem~\ref{thm:lowercount}. This proves \eqref{eq:pressure},
for example with $\eta_s=\min\{\gamma/2,1/(2s)\}$.
Moreover, the first display of the proof gives
\[
       \E_z\left[f_{zD}(q_{zD})-f_{zD}(Q)\right]
                           \le C_{s,A}\rho^{\eta_s}.
\]
By \eqref{eq:deriv} the loss in brackets is at least
$(Q-q_{zD})^2/2$. Cauchy--Schwarz proves \eqref{eq:mean}.
\end{proof}

For constant $b=zD$ this identifies the limiting occupied
fraction even where the activity $z$ itself tends to zero.
For example at $b=2^{s-1}$ the limiting fraction is one half.
At fixed positive activity the comparison in
\eqref{eq:mean} is an absolute error. It need not be smaller
than the vacancy of the maximizing point.

\begin{cor}\label{cor:vacancy}
For a $D$-regular linear $s$-uniform hypergraph and
$z$ in a fixed compact subinterval of $(0,\infty)$ there
exists $\alpha_s>0$ such that
\[
 \frac1m\log Z(z)=\frac1s(\log(zD)-(s-1))+O_s(D^{-\alpha_s}),
 \qquad \E_z(1-Q)=O_s(D^{-\alpha_s}).
\]
Constants may also depend on the activity interval. In
particular the second estimate holds for a uniformly random
matching, independently of $m$.
\end{cor}
\begin{proof}
Use $\rho=1/D$, $A=2$ for large $D$. We have
$1-q_{zD}\le(zD)^{-1/s}$, so the mean assertion follows
from \eqref{eq:mean}. Replacing $q_{zD}$ by one in the
pressure costs $O_s(D^{-1/s}\log D)$ by the same continuity
bound, which gives the first assertion after decreasing the
exponent.
\end{proof}

For regular linear graphs the pointwise question was studied
by Kahn and Kim \cite{KK}. Lee \cite{Lee1} constructs regular
linear hypergraphs in which individual vertices have extremely
different probabilities of being uncovered. Gupta
\cite[Theorems 1.1 and 1.2]{Gupta} proves bounds of order
$\log\log D/\log D$ for average vacancy, including a result
under just a maximum degree assumption with a density term.
Our estimate improves that order in the regular case.
Bennett and Frieze \cite[Theorem 4]{BF} obtain sharp leading
counts with hypotheses relating the order and degree. Lee
\cite[Theorem 1.1]{Lee2} gives the first correction in the
regular linear case with $D\ge m^\eps$ for fixed $\eps>0$
and $s\ge3$. In particular the true average vacancy there at
$z=1$ is asymptotic to $D^{-1/s}$. The exponent $\alpha_s$
from the elementary argument above is much smaller.

\subsection{Conditioning on the size}

For a uniform matching of size $j$, the estimates of
Section~\ref{sec:marginals} give more information in the
interior. Suppose $q=sj/m$ stays in $[c,1-c]$ with fixed
$c>0$. Then, with $\rho=\lambda/D\to0$, there is a
$\beta_s>0$ such that
\begin{equation}\label{eq:profile}
 \frac1m\sum_v|\Prob(v\text{ uncovered})-(1-q)|
 +\frac1m\sum_e|\Prob(e\in X)-q/D|
                         =O_{s,c}(\rho^{\beta_s}).
\end{equation}
Indeed, by Theorem~\ref{thm:lowercount} and
Proposition~\ref{prop:stability} with $\theta=1/2$ the sum
of the two entropy losses divided by $m$ is
$O_s(\rho^\gamma+\rho^{1/(2s)}+\log(m+1)/m)$. The proof of
Corollary~\ref{cor:marg} takes a square root of this bound.

A consequence for a prescribed collection $E_0$ of edges
is
\[
       \E|X\cap E_0|=(q/D)|E_0|+O_{s,c}(m\rho^{\beta_s})
\]
with a common constant for all $E_0$. This follows just by
summing. A similar statement is true of the number of
uncovered vertices in any prescribed vertex subset. This use
of the entropy loss requires no transitivity.

\subsection{A large deviation estimate at fixed rescaled activity}

There is an exact exponential rate for the distribution of
$Q$ at $z=b/D$ when $b$ is fixed. For $0\le a_1<a_2\le1$,
\begin{equation}\label{eq:large}
 \lim_{\rho\to0}\frac1m\log\Prob_{b/D}(a_1<Q<a_2)
       = \max_{a_1\le q\le a_2} f_b(q)-f_b(q_b).
\end{equation}
The formula is understood along any sequence satisfying the
regularity and pair bound assumptions. Closing either or
both interval endpoints leaves the limit unchanged.

For the upper bound apply \eqref{eq:uppercount} term by
term and multiply the largest bound by at most $m+1$.
For the lower bound choose an interior point of the interval,
round to a grid point within $s/m$ and use
Theorem~\ref{thm:lowercount}. Approximate the maximum of
the continuous function $f_b$ by such interior points.
Subtract \eqref{eq:pressure} in both directions. In
particular the endpoint assertion does not require existence
of perfect matchings.

\section{A second counting argument using ground set labels}\label{sec:label}

We return to the geometry of faces. We give another derivation
of the upper bound needed for sampling. Besides avoiding the
completion, the proof shows how little information suffices to
decorrelate coverage indicators on a typical boundary. The
purpose of this section is to isolate that fact. The later
coloring arguments can use Corollary~\ref{cor:uniform} directly.

\subsection{Partial designs}

Take integers $1\le t<k$ and put $s=\binom kt$. A block is
a $k$-set. Write $\partial_t B$ for the set of its $t$-subsets.
The complete auxiliary hypergraph on the $t$-sets of $[n]$
has the parameters
\begin{equation}\label{eq:design}
 m=\binom nt,\quad D=\binom{n-t}{k-t},\quad
 \lambda=\binom{n-t-1}{k-t-1},\quad
 \frac{\lambda}{D}=\frac{k-t}{n-t}.
\end{equation}
Indeed a pair of distinct $t$-sets has union of size at least
$t+1$. A matching in this hypergraph is a partial Steiner
system with these parameters. Theorem~\ref{main:count} gives
its count at any fixed interior density as $n\to\infty$.

There is an analogous partite model. Use $k$ classes of size
$n$ and all transversal $k$-sets, meaning one point from each
class. Use only transversal $t$-sets as vertices. The
parameters are
\begin{equation}\label{eq:partite}
          m=\binom kt n^t,\qquad D=n^{k-t},\qquad
          \lambda=n^{k-t-1}.
\end{equation}
A matching is now a set of words no two of which agree on
$t$ coordinates. In particular the count at interior density
has the same rate as in \eqref{eq:design}, with $m,D$ changed.
All of these formulas take $k,t$ fixed before increasing $n$.

\subsection{Conditioning on a small set of labels}

For the rest of this section use the complete model
\eqref{eq:design}. Assign each $t$-set $v$ an indicator
$Y_v$. Their joint law is arbitrary. Set $h=k-t$.
At a step choose independently a uniform $h$-set of ground
labels and reveal that set and the indicators on every
$t$-set meeting it. Let $\cF_j$ be the information after
$j$ such steps. Choose $J$ independently and uniformly
from $\{0,\ldots,l-1\}$ and use the information
$\cF=(J,\cF_J)$. Write
\[
          p_{v,j}=\E(Y_v\mid\cF_j),\qquad
          p_v=\E(Y_v\mid\cF).
\]
The same notation for information and the sigma field it
generates will be used throughout.

\begin{lem}\label{lem:decor}
Let $B$ be a uniform $k$-set sampled independently. Then
\begin{align}
 &\E_B\E\left|
      \E\left(\prod_{v\in\partial_t B}Y_v\ \middle|\ \cF\right)
                           -\prod_{v\in\partial_t B}p_v\right|
       \le\frac{s}{\sqrt{l\pi}},\qquad
       \pi=\frac{\binom{n-t}h}{\binom nh}.
 \label{eq:decor}
\end{align}
The notation $\E_B$ averages the conditional expressions
computed for fixed $B$. Also
\[
      \Ent(Y)\le lh\binom{n-1}{t-1}\log 2+
                 \sum_v\E H_2(p_v),
\]
where $H_2(p)=-p\log p-(1-p)\log(1-p)$.
\end{lem}

\begin{proof}
The entropy estimate follows by conditioning first on the
independent step count and the sampled label sets. At most
$lh\binom{n-1}{t-1}$ indicator values are revealed. Conditional
on the information obtained, subadditivity bounds the entropy
of the remaining indicators by the indicated sum.

For any fixed $v$ the increments of the conditional means are
orthogonal in $L^2$. In fact the conditional expectation of an
increment given all earlier information is zero. Thus
\begin{equation}\label{eq:energy}
       \E(p_{v,J+1}-p_{v,J})^2=
           \frac{\E p_{v,l}^2-\E p_{v,0}^2}{l}\le1/l .
\end{equation}
Independently choose a uniform $t$-set $v$ and take the next
$h$-set $I$ at step $J+1$. Conditional on $I\cap v=\varnothing$
the pair $(v\cup I,v)$ is a uniform $k$-set with a uniform
distinguished $t$-subset. Every other $t$-subset of $v\cup I$
meets $I$. Its indicator is therefore revealed at the next
step.

For any fixed disjoint $v,I$ and any subset $S$ of the other
faces, the tower property gives
\[
 \left|\E\left((Y_v-p_v)\prod_{w\in S}Y_w
                                  \ \middle|\ \cF,I\right)\right|
     \le\E\left(|p_{v,J+1}-p_{v,J}|\ \middle|\ \cF,I\right).
\]
For these fixed indices the conditional expectation on the
left agrees with that given $\cF$ alone, by independence of
the next label set. Average over the disjoint pair. The mean
right side is at most $1/\sqrt{l\pi}$ by
\eqref{eq:energy} and Cauchy--Schwarz.

Finally order the $s$ faces of $B$ uniformly at random.
Replace the indicators in the product by their conditional
means successively. At each position the singled out face
has the distinguished distribution above. The already replaced
factors are bounded and measurable, and the unreplaced ones
are among the other faces. Summing the $s$ bounds proves
\eqref{eq:decor}.
\end{proof}

Taking $l=\lfloor\sqrt n\rfloor$ makes the entropy cost
$o(m)$ and the right side of \eqref{eq:decor} tend to zero.
It is relevant that the error concerns the absolute value
\emph{after} conditioning. This permits a new edge weight
chosen from the revealed data.

\subsection{Applying the conditioning to a matching}

Take $X$ uniform among matchings of size $j$ and $Y$ its
coverage vector. We may suppose the count is positive and
$q=sj/m$ is bounded away from zero and one. Given $Y$, the
extra information in $\cF$ is independent of $X$, so
\[
           \log N_j=\Ent(Y)+\Ent(X\mid Y,\cF).
\]
Write $U$ for the set of covered vertices. Fix $\eps>0$
less than one. With $a_v=\max\{p_v,\eps\}$ define
\[
        w_e=\prod_{v\in e}a_v^{-1},\qquad
        D_v^*=\sum_{\substack{e\ni v\\e\subseteq U}} w_e .
\]
These weights on the induced hypergraph are bounded by
$\eps^{-s}$. They need not be feasible as in
\eqref{eq:capacity}. Instead \eqref{eq:decor} gives
\begin{align}
  \E\sum_{v\in U}D_v^*
      &=s\sum_e \E\left(w_e\prod_{v\in e}Y_v\right)
       \le mD(1+o(1)).
 \label{eq:sumweights}
\end{align}
Indeed the weighted product of the $p_v$ is at most one
on every edge, and the mean error is bounded by
$\eps^{-s}s/\sqrt{l\pi}$.

Given $Y,\cF$ the matching is perfect on $U$. Repeat
\eqref{eq:priority} on this set. For a fixed matching the
sum over $v\in U$ of the exceptional weights $b_v$ is at
most $|U|\binom s2\lambda\eps^{-s}$ by the same pair
count as in \eqref{eq:badweight}. The conditional expected
available weight at priority $x$ is at most
$b_v+x^{s(s-1)}D_v^*$. Since $|U|=qm$ is deterministic,
Jensen's inequality over a uniform member of $U$ and over
the experiment gives
\begin{align*}
 \Ent(X\mid Y,\cF)
 &\le \E\sum_{v\in U}\log a_v\\
 &\quad+\frac{qm}{s}\int_0^1
 \log\left(\binom s2\lambda\eps^{-s}
                +y^{s-1}\frac Dq(1+o(1))\right)\dd y .
\end{align*}
Here the sum of the log weights of matching edges is
$-\sum_{v\in U}\log a_v$, explaining the sign. By
Lemma~\ref{lem:int} and \eqref{eq:design} the integral is
$\log(D/q)-(s-1)+o(1)$ for fixed $\eps$.

It remains to add the entropy of coverage. We have
$\E\sum_{v\in U}\log a_v=\sum_v\E(p_v\log a_v)$.
The scalar inequality
\[
 H_2(p)+p\log\max(p,\eps)
        \le -(1-p)\log(1-p)+\eps/\ee
\]
follows by maximizing $p\log(\eps/p)$ on $[0,\eps]$.
Use concavity and $\sum p_v=qm$. Lemma~\ref{lem:decor}
now gives
\[
             m^{-1}\log N_j\le
                    \mathcal R_s(q,D)+\eps/\ee+o(1).
\]
Let $n$ tend to infinity before letting $\eps$ decrease to
zero. This recovers the upper bound. The coefficient of
$-(1-q)\log(1-q)$ comes here from the uncertainty about
the uncovered vertices. In the completion proof it came
from the weights and number of bijections of the new classes.

\section{Sampling a family with small color classes}\label{sec:sampling}

We now fix $s,r$ and work in a sequence of $s$-uniform auxiliary
hypergraphs with degrees $(1+o(1))D$, maximum degree at most
$D$, and pair degrees at most $\lambda=o(D)$. The complete
and partite systems \eqref{eq:design} and \eqref{eq:partite}
are the intended applications. All $o(1)$ errors in this
section refer to $D\to\infty$ with the displayed parameters
fixed.

\subsection{The first moment}

Choose a positive real $\mu$ and sample edges independently
with probability $\mu/D$ for $D>\mu$. For a fixed $q\in(0,1)$
put $j=\lceil qm/s\rceil$. The expected number of matchings of
size $j$ in the sample is $N_j(\mu/D)^j$. By
Corollary~\ref{cor:uniform} its logarithm divided by $m$ is
at most
\begin{align}
  \Psi_s(q,\mu)+o(1)
       &=-(1-q)\log(1-q)-q+\frac qs(1+\log(\mu/q))+o(1)
       \nonumber\\
       &=q\left(\frac{1+\log(\mu/q)}s-\vphi(q)\right)+o(1).
 \label{eq:psi}
\end{align}
To justify rounding, insert $q'=sj/m$ in the count and
use $j\log(\mu/D)$. The terms with $\log D$ cancel for
$q'$ itself, leaving a continuous function near $q$.
Thus the condition
\begin{equation}\label{eq:test}
                   1+\log(\mu/q)<s\vphi(q)
\end{equation}
makes the probability of such a matching exponentially
small in $m$. The same is true for the event of any larger
matching, since it contains one of size $j$.

Theorem~\ref{main:count} shows that \eqref{eq:psi} is
also the correct exponential rate for the expectation in
these hosts. A positive first moment exponent does not give
a converse for existence of large matchings. We only use the
strict inequality \eqref{eq:test}.

\subsection{Trimming high degrees}

Suppose $0<\mu<r$. Delete every selected edge that contains
a vertex of selected degree larger than $r$. Conditional on
selection of an edge, the other selected edges through a
specified vertex of it form a binomial variable with mean
at most $\mu$. For $t>0$ its exponential moment is bounded
by $\exp(\mu(\ee^t-1))$, by $1+x\le\ee^x$. With
$t=\log(r/\mu)$ the probability that at least $r$ others are
selected is at most
\begin{equation}\label{eq:tail}
         \tau(r,\mu)=\exp\big(r-\mu-r\log(r/\mu)\big)
                \le \exp\left(-\frac{(r-\mu)^2}{2r}\right).
\end{equation}
The inequality uses
$-\log(1-x)\ge x+x^2/2$ for $0\le x<1$.
A union bound within the edge shows that the expected number
remaining is at least
\begin{equation}\label{eq:retention}
             \frac{\mu m}{s}\big(1-s\tau(r,\mu)-o(1)\big).
\end{equation}
We do not need the maximum of all sampled degrees to be small
before deletion. Indeed, when the order grows for fixed $r$,
a bound based on the worst degree would lose the conclusion.

\subsection{Removing short cycles}

A cycle of length $2l$ in the incidence graph has distinct
vertices $v_1,\ldots,v_l$ and distinct hyperedges
$e_1,\ldots,e_l$, with $e_i$ containing $v_i$ and $v_{i+1}$,
indices read cyclically. Here $l\ge2$. The possible ordered
sequences number at most
\[
                  m((s-1)D)^{l-1}\lambda .
\]
Choose $v_1$, take each of the first $l-1$ edges through
the current vertex and pick a new vertex on it. The last
edge must contain the pair $v_l,v_1$. All edges are distinct
in a counted cycle, so its selection probability is
$(\mu/D)^l$. The expected number of cycles of this length
is at most
\[
              m(s-1)^{l-1}\mu^l\lambda/D=o(m).
\]
For any fixed $g$, delete one edge of each remaining cycle of
length at most $g$. The additional expected cost is $o(m)$.
If $g\ge4$ the resulting hypergraph is linear, regardless of
whether the host was linear. If $g\ge6$ every triangle in
its line graph must be supported on a common vertex.

\begin{thm}[Sampling criterion]\label{thm:sample}
Suppose $s,r\ge2$, $g\ge4$, $0<\mu<r$, $0<q<1$ and
\eqref{eq:test} holds. For all sufficiently large hosts
as above there is a subfamily $\cT$ with
\begin{enumerate}
\item maximum degree at most $r$ and incidence girth greater
than $g$,
\item $\nu(\cT)<qm/s$,
\item $|\cT|\ge(\mu m/s)(1-s\tau(r,\mu)-o(1))$.
\end{enumerate}
The fractional chromatic number of its line graph is at least
$\mu(1-s\tau(r,\mu)-o(1))/q$ if the numerator is positive.
\end{thm}

\begin{proof}
Apply both deletions. The event that a forbidden matching
existed before deletion has probability at most
$\exp(-c m)$ for some $c>0$. After deletion there are
at most $rm/s$ edges deterministically, so its contribution
to the expectation is $o(m)$. On the complement there is
an outcome attaining at least the lower estimate in part 3
up to $o(m)$. A matching of size less than $\lceil qm/s\rceil$
has size strictly less than $qm/s$, even when the latter
number is integral. The fractional assertion follows as in
\eqref{eq:ratio}.
\end{proof}

This formulation leaves the choice of ambient order completely
free. It also gives resilience under arbitrary further edge
deletion. If at most a fraction $\delta<1$ of the resulting
edges are removed, the same upper bound on matching size
and the remaining edge count give at least $1-\delta$ times
the stated fractional lower bound. The assertion holds
simultaneously for every such deletion.

\section{Lower bounds from the sampling criterion}\label{sec:lower}

\subsection{The range below the exponential scale}

Take $s=d$, $k=d$, $t=d-1$ in \eqref{eq:partite}. We first
assume $r\ge d$ and let $d$ tend to infinity with
$\log r=o(d)$. Use
\begin{equation}\label{eq:choice}
 \mu=r\left(1-\sqrt{6\log d/r}\right),\qquad
 q=\frac{2\log(dr)}{d}.
\end{equation}
For large $d$ both conditions on the parameters hold,
$d\tau(r,\mu)\le d^{-2}$ and $\mu/r\to1$.
Since $\vphi(q)\ge q/2$,
\[
      1+\log(\mu/q)
      \le 1+\log(dr)-\log(2\log(dr))
      <\log(dr)\le d\vphi(q).
\]
Theorem~\ref{thm:sample} gives
\begin{equation}\label{eq:lowpoly}
         F_{\mathrm f}(d,r)\ge (1-o(1))\frac{dr}{2\log(dr)} .
\end{equation}
For each pair of parameters one first takes the alphabet size
large enough to make the host error as small as desired.
The same reasoning works whenever $\log d=o(r)$ and
$\log r=o(d)$, without the assumption $r\ge d$.

A second choice illustrates the effect of the log term in
\eqref{eq:test}. Set $L=\log(dr)$ and take
\[
                 q=\frac{2}{d}(L-\log L+2).
\]
If $q<1$ and $L$ is large, then
$1+\log(\mu/q)\le L+1-\log(2(L-\log L+2))<
L-\log L+2$. Hence the same argument gives the explicit
bound
\begin{equation}\label{eq:loglog}
 F_{\mathrm f}(d,r)\ge
 \frac{dr(1-\sqrt{6\log d/r})(1-d^{-2})}
                   {2(\log(dr)-\log\log(dr)+2)}
\end{equation}
when $r>6\log d$ and these conditions hold. Taking a
supremum removes the host error. This refinement concerns
the lower bound only. It does not determine a second term
of the extremal function.

\subsection{The exponential range}

Suppose $\log r/d\to a$ with $0<a<1$. Keep $\mu$ from
\eqref{eq:choice}. For any $q\in(q(a),1)$,
\[
                \frac{1+\log(\mu/q)}d\to a<\vphi(q).
\]
Apply Theorem~\ref{thm:sample}, take the lower limit and then
let $q$ decrease to $q(a)$. This gives
\[
                    \liminf F_{\mathrm f}(d,r)/r\ge1/q(a).
\]
For $a\ge1$ the family of $r$ blocks with a fixed face and
distinct last points is partite and its incidence graph is
acyclic. It supplies the assertion with $q(a)=1$.
These arguments prove the lower estimates of
Theorem~\ref{main:scale}.

For a uniform lower bound over all $r\ge d$, if
$\log(dr)<d/2$ the first choice in \eqref{eq:choice} works
for all large $d$, even when $q$ is close to one. Use
$\log(dr)\le2\log r$. If $\log(dr)\ge d/2$, then
$d/\log r\le4$, and the common face example suffices.
Bounded $d$ are covered by the latter example with a change
of absolute constant. This proves the lower estimate of
Theorem~\ref{main:order}.

\subsection{Degrees near the logarithmic scale}

For future use record a version without the asymptotic
requirement $r/\log d\to\infty$. For $2\le r\le d$ choose
\[
          \mu=\ee^{-1}r(2d)^{-1/r},\qquad q=2\log(dr)/d.
\]
Now $\tau(r,\mu)\le(\ee\mu/r)^r=1/(2d)$, and
\eqref{eq:test} holds for large $d$ just as above. Even
under both the partite and girth restrictions the lower bound
is at least
\begin{equation}\label{eq:smallr}
                 \frac{dr}{4\ee\log(dr)}(2d)^{-1/r}.
\end{equation}
In particular if $c_0\log d\le r\le d$ for fixed $c_0>0$,
the maximum in the partite setting has order $dr/\log d$,
by Proposition~\ref{prop:rook}. For unrestricted families
there is in addition the lower bound $d+1$ when $r\ge2$,
but this last example fails the partite restriction.

\section{Covering all requests}\label{sec:requests}

We now turn to the upper estimate. The sparseness of
neighborhoods was sufficient for $d\le r\le d^C$ with fixed
$C$. For larger $r$ the denominator in the cost should be
allowed to grow with $r$. The proof will use a sequence of
partial matchings, obtained by making a small number of
tentative choices in each round. This is a version of the
nibble. Two details of the implementation matter here.
Resources touched by a failed choice can be sacrificed.
Requests touched only by failed choices must remain in the
problem.

\subsection{The model and the stopping rule}

Use the setting of Theorem~\ref{main:cover}. An option is an
edge $\{x\}\cup S$ with $x\in X$ and $S\subseteq Y$ of
size $s$. Deleting extra options at a request never creates
new intersections and a solution of the smaller problem
suffices. Thus we may take the degree of every request to be
the same integer $L$. The bound $R$ on the degrees in $Y$
can also be taken integral by rounding down. We will change
$L$ and $R$ in the proof, always keeping the original pair
bound $\lambda\ge1$.

A partial solution is a matching. We retain all unsatisfied
requests and some of the resources outside this matching.
The options retained for the next round must avoid the used
resources. Further deletion of options is allowed. A solution
of this remaining problem extends the partial solution.
In particular each round need only succeed for the current
finite instance. We do not need the probability of success in
one round to have a common positive lower bound over all orders.

Here and below we use the finite symmetric local lemma
of Erd\H{o}s and Lov\'asz \cite{EL}. We recall the argument.
Suppose events have a dependency graph of maximum degree
at most $B$, meaning each is independent of the joint
collection outside its closed neighborhood. If their
probabilities are at most $p_0$ and
$\ee p_0(B+1)\le1$, the probability of avoiding all is
positive. Indeed for $B\ge1$ set $x=1/(B+1)$, so that
$p_0\le x(1-x)^B$. Induct on the number of events conditioned
to be absent. For an event $A$ split the conditioning into
neighbors and nonneighbors. Its probability given absence
of the nonneighbors alone is at most $p_0$. Given that
absence, the probability of avoiding the indicated neighbors
is at least $(1-x)^B$ by multiplying the successive bounds
from the induction hypothesis. Dividing gives at most $x$
for the desired conditional probability. The induction also
guarantees that the conditioning events have positive
probability, by the same product argument. The case $B=0$
follows from independence.

\begin{lem}[Final assignment]\label{lem:final}
If $R/L\le 1/(16s)$, all requests can be covered.
\end{lem}
\begin{proof}
If there are no requests the result is immediate. Otherwise
$R\ge1$ and $L\ge16s$. Independently at each request choose
one option uniformly. For each pair of conflicting options
at different requests forbid their simultaneous choice. Its
probability is $1/L^2$. A request occurs in at most $LsR$
such events. Events with disjoint sets of requests use disjoint
random variables, so the local lemma applies since
$\ee(2LsR+1)/L^2<1$.
\end{proof}

\subsection{A concentration bound for shared trials}

Many alternatives at one request can depend on the same marks.
The relevant parameter is the maximum number of indicators
to which one trial contributes. The next estimate is a form
of the read-$k$ inequality of Gavinsky, Lovett, Saks and
Srinivasan \cite{GLSS}. We include a proof for the errors
used here.

\begin{lem}\label{lem:read}
Let $U_1,\ldots,U_N$ be indicators determined by a finite
collection of independent trials. If each trial occurs in
the defining sets of at most $b$ indicators, then for
$0<t<1$ each one-sided deviation of $\sum U_i$ from
its mean by at least $tN$ has probability at most
$\exp(-2t^2N/b)$. The assertion also holds with zero
indicators appended.
\end{lem}
\begin{proof}
Take $b$ a positive integer. For nonnegative functions
$g_i$ of the same respective trials, repeated H\"older
inequalities give
\begin{equation}\label{eq:finner}
                \E\prod_i g_i\le\prod_i(\E g_i^b)^{1/b}.
\end{equation}
Indeed integrate in one trial with all others fixed. At most
$b$ factors involve it, so H\"older with exponents $b$,
padding with ones, replaces each such factor by its
conditional $b$-norm in that trial. Induct on the number
of trials. The $b$th power of the replacement has the same
integral as the original $b$th power, and the remaining
incidences have not increased.

For an indicator $U$ put
$K(a)=\log\E\exp(a(U-\E U))$. We have $K(0)=K'(0)=0$
and $K''(a)$ is the variance of a Bernoulli law under
exponential reweighting, hence at most $1/4$. Thus
$K(a)\le a^2/8$. Apply \eqref{eq:finner} with
$g_i=\exp(a(U_i-\E U_i))$ to get an upper bound
$\exp(bNa^2/8)$ on the exponential moment. Taking
$a=4t/b$ and $a=-4t/b$ proves the two estimates.
\end{proof}

We will also use the following elementary weighted tail. If
$Z$ is a sum of independent variables in $[0,A]$ with
$\E Z\le h$, $A>0$, then for $u\ge4h$,
\begin{equation}\label{eq:weightedtail}
                  \Prob(Z\ge u)\le\exp(-u/(2A)).
\end{equation}
Indeed $\ee^{x/A}\le1+(\ee-1)x/A$ on that interval.
Multiply, take expectations, and apply Markov's inequality.

\subsection{A bound for failed choices}

Mark vertices of a graph independently with probability
$p$. A marked vertex is called spoiled if at least one of
its neighbors is marked. We shall apply this definition in
the graph on options where intersecting edges are adjacent,
including options for the same request. It is useful to
control a weighted count of spoiled marks in a specified
region even if many of the spoiling marks are outside it.

\begin{lem}\label{lem:spoil}
Let the graph have maximum degree at most $B\ge1$.
Take fixed weights $0\le c_i\le A$, $A>0$, of sum at most
$W$. Let $Z$ be the sum of the weights of spoiled vertices.
If $u>0$ satisfies $u\ge128p^2BW$ and $pB\le1$, then
\[
                    \Prob(Z\ge u)\le16\exp(-u/(64A)).
\]
\end{lem}
\begin{proof}
The case $p=0$ is immediate. Independently of the marks
split the vertices into red and blue by independent fair
coins. Let $Z'$ count, with weights, red marked vertices
with a blue marked neighbor. Given all the marks, each
spoiled vertex has probability at least $1/4$ to contribute,
by fixing one marked neighbor. Since $0\le Z'\le Z$,
on $Z\ge u$ the conditional probability that
$Z'\ge u/8$ is at least $1/8$. Indeed its expectation is
at least $Z/4$ and the contribution below $u/8$ is at
most $Z/8$. It suffices to bound $\Prob(Z'\ge u/8)$ for
every fixed split.

Expose the marks on the blue side. Let $V$ be the sum of
$c_i$ over all red vertices having a blue marked neighbor.
It is bounded by
\[
         \sum_{j\ {\rm blue}} \one_{\{j\ {\rm marked}\}}
                       \sum_{i\ {\rm red},\ i\sim j}c_i .
\]
This sum has independent summands bounded by $BA$ and
expectation at most $pBW$. By \eqref{eq:weightedtail},
\[
               \Prob(V>u/(32p))\le
                          \exp(-u/(64pBA)).
\]
If $V\le u/(32p)$, the remaining weighted red marks
contributing to $Z'$ have conditional mean at most $u/32$.
They are independent with summands bounded by $A$, so the
conditional probability of $Z'\ge u/8$ is at most
$\exp(-u/(16A))$. Use $pB\le1$ and multiply the sum of
the two failure probabilities by eight.
\end{proof}

The weights will allow several options through a resource to
belong to one request. Merely counting the number of spoiled
requests and multiplying the resulting estimate by the maximum
pair degree would multiply the mean error by that degree.

\section{One round of the covering argument}\label{sec:round}

The following estimates are stated with ample room for
rounding. Let $M$ be a sufficiently large real parameter, held
fixed across the rounds. Put
\begin{equation}\label{eq:step}
       \theta=M^{-12},\qquad \eta=M^{-6},\qquad
       \delta=\theta\eta=M^{-18}.
\end{equation}
Assume the current integer bounds satisfy
\begin{equation}\label{eq:current}
       2\le s\le M,\quad
       \lambda M^{150}\le L\le\ee^M,\qquad
       \frac1{16s}<z=\frac RL\le1 .
\end{equation}
Set
\[
          p=\theta/L,\qquad a=(1-p)^L,\qquad b=(1-p)^R .
\]

\begin{prop}\label{prop:step}
There is a partial solution after which the remaining
instance can be taken to have exactly $L'$ options at
each remaining request and resource degrees at most $R'$,
where
\begin{equation}\label{eq:update}
 \begin{split}
           L'&=\lfloor L(b^s-2\delta)\rfloor,\\
           R'&=\lceil R(ab^{s-1}+4\delta)\rceil .
 \end{split}
\end{equation}
The pair bound $\lambda$ is retained. If all requests
have been covered no further bounds are required.
\end{prop}

\subsection{Equalizing the resources}

Mark each option independently with probability $p$.
Also, for a resource $y$ of degree $d_y$, supply $R-d_y$
private trials of probability $p$ each. All trials are
independent. Call a resource free if none of its incident
options or private trials is marked. It is free with
probability $b$ regardless of its degree. Call a request
quiet if none of its $L$ options is marked. Its probability
of being quiet is $a$.

Accept all marked options that meet no other marked option.
The private trials take no part in this test. Accepted
options form a matching. Remove their requests and discard
every resource that is not free. In particular all resources
used by accepted options are discarded. A request which
was neither quiet nor covered has at least one spoiled mark
at it. This accounts for a third category of requests that
must be carried into the next round.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \i/\lab in {0/quiet,1/covered,2/retry,3/retry}{
 \coordinate (x\i) at (2.95*\i,1.3);
 \node[above,ink] at (x\i) {\small\lab};
 \fill[ink](x\i)circle(2.5pt);}
\foreach \i in {0,1,...,8}{
 \coordinate (y\i) at (1.15*\i-.45,-.6);
 \draw[ink,fill=white](y\i)circle(2.5pt);}
\foreach \i/\j/\k/\col in {0/0/1/ink!45,1/2/3/sea,2/4/6/rust,3/6/8/rust}{
 \draw[very thick,\col](y\j)--(x\i)--(y\k);}
\foreach \i in {2,3,4,6,8}{
 \draw[rust,thick] ([shift={(-.1,-.1)}]y\i)--([shift={(.1,.1)}]y\i);
 \draw[rust,thick] ([shift={(-.1,.1)}]y\i)--([shift={(.1,-.1)}]y\i);}
\end{tikzpicture}
\caption{A round with two resources per option. Each pair
of segments shows one option. The green mark is accepted.
The two red marks collide. Their requests remain, but all
resources touched by the three marks are discarded.
Unshown options and private trials can cause further deletions.}
\end{figure}

\subsection{Available options at a request}

For every request $x$, count its options whose $s$ resources
are free. This count $A_x$ is defined even if $x$ is covered.
Each indicator of availability requires at most $sR$ trials
to be unmarked, so its expectation is at least $b^s$.
A trial involving resource $y$ contributes to at most
$\lambda$ indicators for $x$ through $y$, by the bound
on the pair $x,y$. There are at most $s$ such resources per
trial. By Lemma~\ref{lem:read},
\begin{equation}\label{eq:requestfail}
     \Prob(A_x<L(b^s-\delta))
               \le \exp\left(-\frac{2\delta^2 L}{s\lambda}\right).
\end{equation}
In particular no conditioning on the fate of $x$ was
necessary. At an uncovered request every one of the counted
options really is available, as no other request belongs
to that option.

\subsection{Options at a free resource}

Fix $y$ and condition on its being free. All trials
involving $y$ are thereby set to zero, and the rest are
still independent. Let $B_y$ count incident options whose
request is quiet and whose $s-1$ other resources are free.
For one such option we need absence of marks on the union
of $s$ sets of trials, of nominal total size $L+(s-1)R$.
Intersections of two different sets have size at most
$\lambda$. Also at most $\lambda$ trials per set have
already been set to zero by the conditioning. The union of
remaining required trials has size at least
\[
            L+(s-1)R-\left(\binom s2+s\right)\lambda .
\]
The probability for this indicator is therefore at most
\begin{equation}\label{eq:conditional}
       ab^{s-1}(1-p)^{-s^2\lambda}
                              \le ab^{s-1}+\delta .
\end{equation}
For the last step use $-\log(1-p)\le 2p$,
$\lambda/L\le M^{-150}$ and $s\le M$.

One remaining option trial involves a request and $s$
resources. For any one of these vertices $v$ at most
$\lambda$ options contain both $v$ and $y$. The defining
trial sets thus have multiplicity at most $(s+1)\lambda$.
The same bound applies to a private trial. Appending zeros
to the list of indicators until it has length $R$, we
obtain
\begin{equation}\label{eq:quietfail}
 \Prob\big(B_y>R(ab^{s-1}+2\delta)\mid y\text{ free}\big)
     \le\exp\left(-\frac{2\delta^2R}{(s+1)\lambda}\right).
\end{equation}
We may replace the conditional event in this estimate by the
joint event of being free and violating the bound, with the
same right side as an upper bound.

\subsection{Options that belong to requests needing another attempt}

For fixed $y$ put $c_x$ equal to the number of its options
at request $x$. Give every option at $x$ weight $c_x$,
including options not involving $y$. The sum of the weights
is $L\sum_x c_x\le LR$, and each is at most $\lambda$.
On the graph of intersecting options the maximum degree is
at most $L+sR\le(s+1)L$. Let $C_y$ be the weighted sum of
the spoiled marks in this graph. Then
\begin{equation}\label{eq:retry}
                      \Prob(C_y>\delta R)
                  \le16\exp(-\delta R/(64\lambda)).
\end{equation}
Indeed apply Lemma~\ref{lem:spoil} with $B=(s+1)L$,
$W=LR$ and $u=\delta R$. The hypotheses hold since
$pB=(s+1)\theta\le1$ and
$128(s+1)\theta^2\le\delta$ for large $M$.
This bound is unconditional.

If a request has a mark but no accepted mark, it contributes
at most $c_x$ surviving options at $y$ and contributes at least
$c_x$ to $C_y$. Thus at a free resource the new degree is at
most $B_y+C_y$. It is permissible for $C_y$ to count options
of requests which were covered or to count several marks of
the same request. Both effects only increase the upper bound.

\subsection{Simultaneous choice of the round}

\begin{proof}[Proof of Proposition~\ref{prop:step}]
Forbid the events of \eqref{eq:requestfail},
the joint versions of \eqref{eq:quietfail} and the events
of \eqref{eq:retry}. Each has probability at most
$\exp(-M^2)$ for all sufficiently large $M$, by
\eqref{eq:current} and $R>L/(16s)$.

For clarity, form a bipartite graph with the requests and
resources on one side and the trials on the other, joining
a trial to each vertex it involves. This graph has maximum
degree at most $L+s+1$. Each event is determined by trials
at distance at most five from its indicated vertex. For
$C_y$ one goes from $y$ through an option to its request,
then to a mark at the request, and possibly through another
vertex to a conflicting mark. All other events involve
distances at most three. Joining events at center distance
at most ten gives a dependency graph of degree at most
$4(L+s+2)^{11}$. The logarithm of this bound is $O(M)$,
independent of the number of vertices. The local lemma
gives a choice avoiding every forbidden event.

At an uncovered request there are at least
$L(b^s-\delta)$ surviving options. At a free resource the
degree is at most $R(ab^{s-1}+3\delta)$. Keep an arbitrary
$L'$ options per uncovered request. This is positive by
\eqref{eq:current}, since $b^s\ge1-sRp\ge1-M\theta$.
The maximum resource and pair bounds can only improve.
\end{proof}

The losses in \eqref{eq:update} do not require all the
marks in a round to be far apart. They control the total
number of incident options at requests whose marks fail.
For large uniformity the distinction between this weighted
loss and the number of vertices discarded is especially
important.

\section{Following the degree ratio}\label{sec:iteration}

Write $L_i,R_i$ for the bounds in successive instances, with
$z_i=R_i/L_i$. Use $M=s+\log L_0$ throughout. The other
constants are from \eqref{eq:step}. We will prove that
\[
                 P_i=L_i(1-z_i)^s
\]
loses at most a fixed factor before $z_i$ is small enough
to apply Lemma~\ref{lem:final}. The intuition for this quantity
comes from omitting the rounding and small errors in
\eqref{eq:update}. In a time interval of length $\theta$,
the approximate equations would be
\[
      (\log L)'=-s z,\qquad z'=-z(1-z).
\]
Then $(\log(1-z))'=z$ cancels the first derivative. We
prove the discrete estimates directly.

\subsection{A discrete comparison}

\begin{lem}\label{lem:comparison}
Under \eqref{eq:current}, use $L',R'$ from
\eqref{eq:update} and put $z'=R'/L'$. If also
$1-z\ge 1/M$, then
\begin{align}
 \left|\log(L'/L)+s\theta z\right|&\le 10\delta ,
       \label{eq:logL}\\
 \left|\log(z'/z)+\theta(1-z)\right|&\le 30\delta ,
       \label{eq:logz}\\
       z-z'&\ge \tfrac13\theta z(1-z),\label{eq:decrease}\\
 \log\frac{L'(1-z')^s}{L(1-z)^s}&\ge -100 M^2\delta .
       \label{eq:invariant}
\end{align}
\end{lem}
\begin{proof}
Both $b^s$ and $ab^{s-1}$ are at least $1-s\theta$
by the union bound, so are greater than $9/10$. Also
$1/L,1/R\le\delta$ for large $M$. Thus the logarithm of
the first quotient in \eqref{eq:update} differs from
$s\log b$ by at most $6\delta$ after rounding. The logarithm
of the second differs from $\log a+(s-1)\log b$ by at
most $10\delta$. Since
\[
       |\log a+\theta|\le2\theta^2/L,\qquad
       |\log b+\theta z|\le2\theta^2/L ,
\]
we obtain \eqref{eq:logL} and, by subtracting the logarithms,
\eqref{eq:logz}.

Put $v=1-z$ and $w=\theta v$. Then $w\ge\theta/M$
and $30\delta=o(w)$. For sufficiently large $M$,
$1-\exp(-w+30\delta)\ge w/3$, giving
\eqref{eq:decrease}. We will need a more accurate version.
For $|h|\le2\theta$ we have
$|\exp(h)-1-h|\le h^2$ for large $M$. Therefore
\[
           |z-z'-z\theta v|\le z(30\delta+4\theta^2)
                                                    \le31\delta .
\]
Dividing by $v$ gives
\[
             \frac{1-z'}{1-z}=1+\theta z+\zeta,
                       \qquad |\zeta|\le31M\delta.
\]
The logarithm on the right differs from $\theta z$ by
at most $40M\delta$ since $\theta^2=o(\delta)$.
Multiply by $s\le M$ and use \eqref{eq:logL}. This
proves \eqref{eq:invariant}.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=8.8cm,y=3.8cm]
\draw[->,ink](0,0)--(1.09,0)node[below]{$z$};
\draw[->,ink](0,0)--(0,1.14)node[above]{$(L/L_0)^{1/s}$};
\draw[ink!50,dotted](.8,0)--(.8,1)--(0,1);
\draw[sea,very thick,domain=0:.8,samples=80]plot(\x,{.2/(1-\x)});
\draw[sea,->,very thick](.602,.502)--(.545,.438);
\draw[rust,dashed](0,.2)--(.84,.2);
\fill[sea](.8,1)circle(.35mm);
\node[above right,ink]at(.8,1){start};
\node[left,ink]at(0,.2){$1-z_0$};
\node[below,ink]at(.8,0){$z_0$};
\node[left,ink]at(0,1){$1$};
\node[ink]at(.34,.8){$(1-z_0)/(1-z)$};
\end{tikzpicture}
\caption{The ideal trajectory with $z_0=4/5$. Time runs
from right to left. The vertical coordinate takes an $s$th
root to show the remaining list size on the scale of the
unused fraction of resources. Inequality \eqref{eq:invariant}
controls the accumulated error before taking this root.}
\end{figure}

\subsection{Termination}

\begin{proof}[Proof of Theorem~\ref{main:cover}]
If $z_0\le1/(16s)$, use Lemma~\ref{lem:final}. Otherwise
we can start Proposition~\ref{prop:step}. We apply it only
while $z_i>1/(16s)$ and requests remain. Set
\[
                   N=\lceil 12 M\theta^{-1}\log(16M)\rceil.
\]
As long as the comparisons are applicable,
$1-z_i\ge 1/M$ by \eqref{eq:decrease}. Also $L_i\le L_0$.
For every $i\le N$ reached by the process,
\[
       P_i\ge P_0\exp(-100 N M^2\delta)\ge\tfrac12 P_0 ,
\]
because $NM^2\delta=O(M^{-3}\log M)$. Thus
$L_i\ge P_i\ge\lambda M^{150}$. This proves inductively
that all the hypotheses of the comparison and the round
continue to hold whenever a further round is needed through
index $N-1$.

If the procedure continued that long, \eqref{eq:decrease}
would imply
\[
          z_N\le z_0\exp(-N\theta/(3M))<1/(16s).
\]
Hence it ends by time $N$ with a solution or an instance
covered by Lemma~\ref{lem:final}. Combine the resulting
matchings in reverse order. Different rounds use disjoint
resources and different requests, so their union is the
required matching.
\end{proof}

The argument avoids a rate of convergence depending on the
size of the starting family. The radius of dependence in a
single step is bounded by an absolute constant. No assertions
of independence between remaining options from different
rounds were used.

\subsection{A necessary bound for the abstract covering problem}

The quantity in \eqref{eq:criterion} is sufficient with a
large polynomial margin. For comparison one can construct
abstract systems with no solution by a first moment argument.
The next statement concerns general requests. It gives a
separate obstruction from the one using color classes, since
it can forbid every simultaneous choice.

\begin{prop}\label{prop:requestbad}
Fix integers $s,L,R\ge2$ with $R\le L$. If
\begin{equation}\label{eq:requestbad}
      \log L < s\big(\vphi(R/L)-\vphi(1/L)\big),
\end{equation}
then there is a linear system with $L$ options per request,
at most $R$ options per resource and $s$ resources per option
having no solution. Its incidence graph may have arbitrarily
large prescribed girth.
\end{prop}

\begin{proof}
Take $n$ requests with $L$ distinct option labels per request,
where $nL/R$ is integral. For each of $s$ parts independently,
take $nL/R$ resources with $R$ labeled places per resource and
assign all $nL$ option labels bijectively to the places,
uniformly at random. A label at its request now specifies one
resource in each part. We allow coincident choices at this
stage, retaining labels.

For a fixed selection of $h$ requests and one option at each,
the probability of using distinct resources within one part is
\[
      \frac{(nL/R)_h R^h}{(nL)_h},
      \qquad (a)_h=a(a-1)\cdots(a-h+1).
\]
If $h/n\to t$ with $0<t\le1$, the logarithm of this ratio
divided by $n$ tends to
\[
         -t\big(\vphi(tR/L)-\vphi(t/L)\big).
\]
This follows by the factorial estimate, also when $t=1$
and $L=R$. Indeed $\int_0^u\log(1-x)\dd x=-u\vphi(u)$.
There are $\binom nh L^h$ selections, so the logarithm of the
expected number of partial solutions of this size divided
by $n$ tends to
\[
       H_2(t)+t\log L-st\big(\vphi(tR/L)-\vphi(t/L)\big).
\]
The hypothesis makes this negative at $t=1$. Fix $t<1$
sufficiently close to one so that it is still negative.
With probability tending to one there is no matching
covering $\lceil tn\rceil$ requests.

We check that short incidence cycles can be removed by
discarding $o(n)$ requests. Regard the options as one side
of the incidence graph and requests and resources together
as the other. Fix a cycle length $2j$, $j\ge2$. The number
of choices for a first option is $nL$. Each step from an
option through a specified type of vertex to a new option
has boundedly many choices after the corresponding
incidences are exposed. For precision, count a cycle by
its ordered list of $j$ distinct options, with each link
specified to be a request or one of the $s$ resource parts.
Links of the same type use disjoint pairs of options since
a cycle is simple and each option uses one vertex of each
type. If there are $a$ request links, there are $O(n^{j-a})$
possible lists satisfying them. For $b$ links of any one
resource type the probability of satisfying all the pair
equalities is $O(n^{-b})$, exposing the pairs successively.
For each pair the second place has at most $R-1$ acceptable
locations out of at least $nL-2j$ remaining. Independence
of the parts gives total probability $O(n^{-(j-a)})$.
Thus the expected number of cycles of any fixed length is
bounded.

By Markov's inequality we may choose an outcome with the
stated obstruction and at most $\sqrt n$ cycles of all
forbidden lengths together. For each such cycle discard a
request owning one of its options, removing all options at
the discarded request. This kills the cycle even if the
request was outside it. Include length four among the
forbidden lengths. The remaining system is linear and has
more than $\lceil tn\rceil$ requests, all with $L$ options.
It cannot have a solution. Resource degrees only decreased.
\end{proof}

For $R/L\to z\in(0,1)$ and $\log L/s\to a>0$ with
$s\to\infty$, the proposition gives counterexamples when
$a<\vphi(z)$. Theorem~\ref{main:cover} gives a solution
for every linear instance when $a>-\log(1-z)$. For small
positive $z$ the first threshold is asymptotic to $z/2$
and the second to $z$. Thus even in abstract systems with
arbitrarily large fixed girth the exponential dependence on
the number of resources per option has a genuine cost.

\section{A bounded degree construction without trimming}\label{sec:copies}

The lower estimate \eqref{eq:smallr} loses a power of $d$
when $r$ is bounded. In a partite family this leaves a
large gap from the upper bound even at $r=2$. We now remove
that loss. This argument uses both directions of the
enumeration theorem and the conditioning of
Section~\ref{sec:label}. Together they give the order of the
partite answer for the full range of degrees.

Use either complete host of \eqref{eq:design} or
\eqref{eq:partite}. Write $\cA$ for the auxiliary
$s$-uniform hypergraph, $s=\binom kt$. Recall that its
vertices are $t$-sets, also called faces here. For a
subfamily of its edges write $G$ for its line graph, so
two original blocks are adjacent if they share a $t$-set.
Define
\begin{equation}\label{eq:omega}
 \Omega_{s,r}(q)=
          -(1-q)\log(1-q)+(r-q)\log(1-q/r)
                               +\frac rs H_2(q/r).
\end{equation}

\begin{thm}\label{thm:copies}
Fix $k,t$ as above, an integer $r\ge2$, $0<q<1$ and
an integer $g\ge4$. If $\Omega_{s,r}(q)<0$, then for
every $\eps>0$ and all sufficiently large $n$ there is
a subfamily of either host with maximum face degree $r$
or less, incidence girth greater than $g$, at least
$(1-\eps)rm/s$ blocks and matching number less than
$qm/s$. In particular the supremum of $\cf(G)$ for these
restrictions is at least $r/q$.
\end{thm}

\subsection{Copies and marked submatchings}

Make $r$ distinct copies of each face. For every auxiliary
edge include all $r^s$ ways of choosing one copy of each of
its vertices. This gives a hypergraph $\cA^*$ on $rm$
vertices with degree $D^*=r^{s-1}D$ and pair degree at most
$r^{s-2}\lambda$. Two copies of the same face cannot lie on
one edge. Choose a matching $X$ of
\[
                     l=\lfloor prm/s\rfloor
\]
edges in $\cA^*$ uniformly, where $p<1$ will be fixed
sufficiently close to one. The projected family of blocks
has maximum degree at most $r$ counting repetitions. At
this point distinct edges may project to the same block.
Write $p_n=sl/(rm)$ and $j=\lceil qm/s\rceil$,
$q_n=sj/m$. We take $pr>q$.

We count pairs $(X,A)$ where $A$ is a submatching of $X$
with $j$ edges whose projections are disjoint as edges of
$\cA$. Color $A$ red and $X\setminus A$ blue. Write $Z$
for the number of pairs and $N^*_l$ for the number of
choices of $X$. We will prove
\begin{equation}\label{eq:pairratio}
   \limsup_{p\uparrow1}\limsup_{n\to\infty}
       \frac1m\log\frac{Z}{N^*_l}\le \Omega_{s,r}(q).
\end{equation}
The two limits are in this order to ensure that we work
only with matchings of fixed interior density in the
enumeration theorem. In particular the proof requires no
perfect designs or divisibility assumptions.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.94cm,y=.85cm]
\foreach \i in {0,...,6}{
 \draw[ink!35,rounded corners] (1.63*\i-.35,-.35)rectangle(1.63*\i+.35,2.35);
 \foreach \j in {0,1,2}{\fill[ink](1.63*\i,\j)circle(2pt);}
 \node[below,ink] at (1.63*\i,-.42){$v_{\i}$};}
\draw[very thick,rust](0,2)--(1.63,2)--(3.26,2);
\draw[very thick,rust](6.52,2)--(8.15,2)--(9.78,2);
\draw[sea,very thick](0,1)--(1.63,0)--(4.89,1);
\draw[sea,very thick](3.26,0)--(6.52,1)--(9.78,0);
\draw[sea,very thick](1.63,1)--(4.89,2)--(8.15,1);
\end{tikzpicture}
\caption{Three copies of each face. Projecting identifies
each column. The red edges must use different columns
from one another. The other edges may revisit a column,
but they cannot use an occupied copy.}
\end{figure}

\subsection{Conditional entropy of a marked matching}

When $Z>0$ take the uniform law on pairs. Let $Y_v$ be the
indicator of a red copy at the original face $v$. At most
one red copy is allowed. Apply the exposure of
Lemma~\ref{lem:decor} to these indicators with
$\lfloor\sqrt n\rfloor$ steps available. For the partite
model take at each step a uniform transversal $(k-t)$-set
instead. Conditional on its parts being complementary to
the parts of a uniform transversal $t$-set, their union
is a uniform block with a uniform marked face. This
conditioning has probability $1/\binom kt$, independent
of $n$. A step reveals at most $(k-t)\binom{k-1}{t-1}
n^{t-1}$ indicators. Thus the proof of the lemma holds
unchanged with this conditioning event and reveal cost.
In both models write $a_v=\E(Y_v\mid\cF)$. We have
$\sum_v a_v=q_n m$ and
\begin{equation}\label{eq:red}
    \Ent(Y)\le\sum_v\E H_2(a_v)+o(m).
\end{equation}
We will also use
\begin{equation}\label{eq:blue}
 \E_e\E\left|
   \E\left(\prod_{v\in e}(r-Y_v)\ \middle|\ \cF\right)
                      -\prod_{v\in e}(r-a_v)\right|=o(1),
\end{equation}
where $e$ is a uniform edge of $\cA$. Indeed the replacement
argument of Lemma~\ref{lem:decor} works with every other
factor bounded by $r$ instead of one, losing at most
$r^{s-1}$. This is fixed for the inner limit.

After $Y$, specify the red copy at each covered red face
and the set of all unused copies. Their combined conditional
entropy is at most
\[
                q_nm\log r+rm H_2(p_n).
\]
For the latter term use the binomial bound
$\binom ab\le\exp(aH_2(b/a))$, which follows by keeping
one term of the binomial expansion at success probability
$b/a$. Denote these data together with $Y$ and $\cF$ by
$\mathcal D$. The red and blue vertex sets $U_R$ and $U_B$
are now specified. The remaining choices are perfect
matchings on the induced hypergraphs of each color. We
can add separate entropy bounds by conditional subadditivity.
Adding $\cF$ here does not reduce the entropy we need to
bound, since given $Y$ it uses only independent label choices.

For clarity we give the estimate for both colors at once.
Put $w_n=rp_n-q_n$ so $|U_R|=q_nm$, $|U_B|=w_nm$.
Fix $0<\zeta<1$. Define factors
\[
                f_{R,v}=\max(a_v,\zeta),\qquad
                f_{B,v}=r-a_v .
\]
An edge on copies above $e$ has weight
$\prod_{v\in e}f_{i,v}^{-1}$ for color $i\in\{R,B\}$.
On red vertices there is just one possible copy at each
face with $Y_v=1$. On blue vertices the number of possible
copies is at most $r-Y_v$. Therefore the expected sum of
weighted degrees on each colored vertex set is at most
\begin{equation}\label{eq:coloredweight}
                         mD(1+o(1)).
\end{equation}
Indeed the sum over lifts of one edge is bounded in red by
$\prod Y_v/f_{R,v}$ and in blue by
$\prod(r-Y_v)/f_{B,v}$. Conditional products of the means
give ratios at most one, and the two absolute errors tend
to zero on average by \eqref{eq:decor} and \eqref{eq:blue},
since all inverse factors are bounded for fixed $\zeta$.
Multiply by the number $mD/s$ of edges and by $s$.
In particular \eqref{eq:coloredweight} involves $D$, the
original degree before making copies.

Write $P_i$ for the matching of color $i$ and $c_i$ for
$q_n$ or $w_n$ respectively. The priority proof with
\eqref{eq:coloredweight} gives
\begin{align}
 \Ent(P_i\mid\mathcal D)
 &\le \E\sum_{v^*\in U_i}\log f_{i,v}
       +\frac{c_i m}s\left(\log(D/c_i)-(s-1)+o(1)\right).
 \label{eq:twoent}
\end{align}
Here $v$ is the original face of $v^*$. To verify the error
explicitly, in the integral of Section~\ref{sec:label}
the exceptional term is at most
$\binom s2 r^{s-2}\lambda\zeta^{-s}$ after averaging
over $U_i$. The coefficient of $y^{s-1}$ is at most
$(D/c_i)(1+o(1))$. Both $c_i$ are bounded away from zero
for fixed $p$ close to one, and $\lambda/D\to0$. Hence the
same integral estimate applies. The log weights subtract
once per covered copy, as in \eqref{eq:priority}.

For red the first term in \eqref{eq:twoent} is
$\sum_v\E a_v\log\max(a_v,\zeta)$. For blue it is at most
$\sum_v\E(r-a_v)\log(r-a_v)$ because $\log(r-a_v)\ge0$.
Combine the two with \eqref{eq:red} using
\[
 H_2(a)+a\log\max(a,\zeta)+(r-a)\log(r-a)
   \le G_r(a)+\zeta/\ee ,
\]
where
\[
               G_r(a)=-(1-a)\log(1-a)+(r-a)\log(r-a).
\]
This function is concave on $[0,1]$ since on its interior
$G_r''(a)=1/(r-a)-1/(1-a)<0$. The average is bounded
by $G_r(q_n)+\zeta/\ee$. We obtain
\begin{align}
 \frac{\log Z}{m}
 &\le q_n\log r+rH_2(p_n)+G_r(q_n)+\zeta/\ee+o(1)
 \nonumber\\
 &\quad+\frac{rp_n}s\big(\log D-(s-1)\big)
                -\frac{q_n\log q_n+w_n\log w_n}s.
 \label{eq:Zupper}
\end{align}

\subsection{Subtracting the count of all choices}

By Theorem~\ref{main:count} on $\cA^*$,
\begin{align*}
  \frac{\log N_l^*}{m}
     &= -r(1-p_n)\log(1-p_n)\\
     &\quad+\frac{rp_n}s
             \big(\log D+(s-1)\log r-\log p_n-(s-1)\big)+o(1).
\end{align*}
Subtract before taking limits. The coefficients of $\log D$
agree exactly. Send $n$ to infinity, then $\zeta$ to zero
and $p$ to one. The result is
\[
 q\log r+G_r(q)
     -\frac{q\log q+(r-q)\log(r-q)+r(s-1)\log r}{s}.
\]
Using $rH_2(q/r)=r\log r-q\log q-(r-q)\log(r-q)$
gives exactly \eqref{eq:omega}. This proves
\eqref{eq:pairratio}. In particular, for fixed $p$ sufficiently
close to one, a uniform $X$ admits no such red submatching
with probability tending to one.

\subsection{Cycles after projection}

A random matching is not an independent sample of edges.
We therefore give a counting argument to remove the short
cycles in its projection. Keep distinct block occurrences
as distinct vertices of the incidence graph until the end.
Every occurrence has degree $s$, every original face has
degree at most $r$. If at least $\delta m$ cycles of
length at most $g$ are present for fixed $\delta>0$, there
are at least $c m$ vertex-disjoint such cycles, for
$c=c(s,r,g,\delta)>0$ and large $m$. This follows by greedy
selection since the number of cycles of bounded length
through any vertex is bounded in terms of the degrees and
$g$. Some one length $2a$ then gives at least $b=\lfloor
c' m\rfloor$ disjoint cycles for a positive $c'$ which we
may decrease so that $ab\le l/2$.

For a single cycle of length $2a$ there are at most
\[
                  C m D^{a-1}\lambda
\]
possible specifications in the host, including all choices
of the copies. Follow the cycle as in Section~\ref{sec:sampling},
with at most $r^s$ choices per block. This bound allows
repeated projections. Dividing by $b!$ to forget the order
of the cycles, the number of matchings containing such a
collection is at most
\[
       \frac{(C m D^{a-1}\lambda)^b}{b!}
            \binom{r^s mD/s}{l-ab}
       \le \exp(O(m))D^l(\lambda/D)^b .
\]
The estimate uses $b=\Theta(m)$, $l-ab=\Theta(m)$ and
$\binom Nk\le(\ee N/k)^k$. By the lower estimate for
$N_l^*$ the denominator is at least $D^l\exp(-O(m))$.
Since $\lambda/D\to0$, the probability tends to zero.
Take a union over the finitely many lengths.

\begin{proof}[Proof of Theorem~\ref{thm:copies}]
We can assume $0<\eps<1$. Choose $p>1-\eps/3$ close
enough to one that \eqref{eq:pairratio} gives exponential
decay of $Z/N_l^*$. Take $\delta<\eps r/(3s)$. The preceding
estimates give a matching with no forbidden red submatching
and fewer than $\delta m$ short cycles after projection.
Delete one projected block occurrence per such cycle.
Since $g\ge4$, no two copies of the same block can remain.
The resulting family has at least $(1-\eps)rm/s$ blocks
for all sufficiently large $n$. A matching of size $j$ in
the projection would supply the forbidden submatching of
$X$. Apply \eqref{eq:ratio} and then let $\eps$ decrease
to zero.
\end{proof}

\section{From one-sided matching to list coloring}\label{sec:consequences}

\subsection{Color names at incidences}

Let $\cH$ be any $s$-uniform hypergraph of maximum degree
at most $r$ and maximum pair degree at most $\lambda$,
where $s,r\ge2$, $\lambda\ge1$. We allow the following
generalization of list edge coloring. Each edge $e$ has a
list $L_e$. At each incidence $v\in e$ prescribe an injection
\[
                    \sigma_{e,v}:L_e\longrightarrow C_v
\]
into a set of local color names. Two edges through $v$ must
use different names at $v$. For ordinary list coloring all
the injections use the original names. The present version
allows a different naming at each incidence. Arbitrary
pairwise forbidden correspondences need not arise from
these injections.

Give every edge one request. For each of its colors $c$
make one option that uses the resources
\[
                (v,\sigma_{e,v}(c))\qquad (v\in e).
\]
A resource is in at most $r$ options by injectivity.
A request and a resource are together in at most one.
Resources based at the same vertex never occur together,
and those at distinct vertices have pair degree at most
$\lambda$. Thus Theorem~\ref{main:cover} applies with the
same $\lambda$. A covering matching gives exactly the
assignments we require.

\begin{cor}\label{cor:list}
Suppose the lists have at least $L$ colors. Put $M=s+\log L$.
For all sufficiently large $M$ the incidence constraints
can be met if
\[
              \frac rL\le1-1/M,\qquad
              L(1-r/L)^s\ge\lambda M^{160}.
\]
\end{cor}

Here the resources can be restricted to the images of finite
sublists. No upper bound on the union of lists occurs in
the conditions.

\subsection{An explicit choice of the list size}

We extract an estimate which retains the effect of the
pair bound. Put
\begin{equation}\label{eq:H}
              H=s+\log r,\qquad
              u=\log(r/\lambda)-170\log H .
\end{equation}

\begin{prop}\label{prop:explicit}
For $H$ sufficiently large and $u\ge1$, lists of size
\begin{equation}\label{eq:explicit}
           L=\left\lceil
               \frac{r}{1-\max\{2/H,\exp(-u/s)\}}
                        \right\rceil
\end{equation}
suffice in Corollary~\ref{cor:list}.
\end{prop}
\begin{proof}
We have $1/(1-\exp(-u/s))\le1+s/u$ by
$\exp(u/s)\ge1+u/s$. Hence $r<L\le r(s+2)+1$ and
$H\le M=s+\log L\le2H$ for large $H$. Now
$1-r/L\ge2/H\ge1/M$ and
\[
         L(1-r/L)^s\ge r\exp(-u)=\lambda H^{170}
                                      \ge\lambda M^{160}
\]
for sufficiently large $H$. The conclusion follows.
\end{proof}

For linear $\cH$ take $\lambda=1$. If $\log r/\log s\to
\infty$ and $r\to\infty$, then $\log H=o(\log r)$ and
$u=(1-o(1))\log r$. In this range
\begin{equation}\label{eq:explicitlim}
          \chi'_\ell(\cH)
             \le (1+o(1))\,\frac{r}{1-\exp(-(\log r)/s)} .
\end{equation}
Here $\chi'_\ell$ denotes the list chromatic index.
To verify the relative error also for $\log r=o(s)$, use
$1-\exp(-x)\sim x$ at zero. For positive finite limits of
$(\log r)/s$ use continuity. When this quotient tends to
infinity both denominators tend to one. Subsequences give
the general assertion.

If the pair bound grows, the same argument gives
\eqref{eq:explicitlim} with $\log(r/\lambda)$ in the
exponent provided $\log H=o(\log(r/\lambda))$. In
particular the incidence constraints can be met with
$(1+o(1))r$ colors per list whenever
$\log(r/\lambda)\gg s+\log\log r$, where here $\gg$
means that the quotient tends to infinity.

\subsection{The upper estimates for face coloring}

\begin{proof}[Completion of the proofs of Theorems~\ref{main:order}
and~\ref{main:scale}]
Apply \eqref{eq:explicitlim} with $s=d$ to the linear
hypergraph of faces. For $d\to\infty$ this gives the
upper bounds in parts 2 and 3 of Theorem~\ref{main:scale}
and the asserted improvement when
$\log d=o(\log r)$ and $\log r=o(d)$. Proposition~\ref{prop:rook}
gives the remaining upper bound in part 1.

For a uniform estimate with absolute constants, take $H$
as in \eqref{eq:H}. If $\log r\ge340\log H$, then
$u\ge(\log r)/2$ for $\lambda=1$ and
\eqref{eq:explicit} is at most
$1+2r(1+d/\log r)$ for large $H$. In the other case
$\log r<340\log(d+\log r)$. For all sufficiently large
$\log r$ this implies $\log r<d$, since otherwise we
would have $\log r<340\log(2\log r)$. Consequently
$\log r\le340\log(2d)$ in that case. With $r\ge d$
Proposition~\ref{prop:rook} gives the desired absolute
constant. Bounded parameters follow from the maximum
degree bound. The lower estimates were proved in
Section~\ref{sec:lower}.
\end{proof}

In this last division into ranges the constant $340$ has no
extremal significance. It keeps every accumulation of error
in the covering argument below the slack reserved in
\eqref{eq:criterion}.

\section{Partite families and the range of small degrees}\label{sec:partite}

Write $F^{\rm part}$ and its list and fractional versions for
the partite maxima. In the word formulation let a coordinate
line be specified by fixing all but one coordinate. We allow
the alphabet size to vary with the example. The following
result answers the order question uniformly in dimension
and line occupancy.

\begin{thm}\label{thm:partite}
There are absolute positive constants $c,C$ such that for
all $d,r\ge2$,
\begin{align}
 c\left(r+\frac{dr}{\log(dr)}\right)
  &\le F_{\mathrm f}^{\rm part}(d,r)
    \le F^{\rm part}(d,r)\le F_\ell^{\rm part}(d,r)
 \nonumber\\
  &\le C\left(r+\frac{dr}{\log(dr)}\right).
 \label{eq:partitefull}
\end{align}
For any prescribed incidence girth bound the lower estimate
still holds. More precisely, uniformly as $d\to\infty$
with $\log r=o(d)$,
\begin{equation}\label{eq:smallsharp}
       F_{\mathrm f}^{\rm part}(d,r)\ge
          (1-o(1))\frac{d(r-1)}{2\log(dr)} .
\end{equation}
\end{thm}

\begin{proof}
For $r\ge d$ the order assertion follows from
Theorem~\ref{main:order} since $\log r\le\log(dr)\le
2\log r$. For $2\le r<d$ the upper estimate follows
from Proposition~\ref{prop:rook} and $\log(dr)\le2\log d$
as $d$ increases. Use greedy coloring for bounded $d$.

For the remaining lower bound we use Theorem~\ref{thm:copies}.
The identity
\[
 \frac{\Omega_{s,r}(q)}q
    =-\vphi(q)+\vphi(q/r)+\frac{r}{sq}H_2(q/r)
\]
follows directly from \eqref{eq:omega}. By \eqref{eq:phi}
and $H_2(x)\le x(1+\log(1/x))$,
\begin{equation}\label{eq:criterion2}
 \frac{\Omega_{s,r}(q)}q
   \le -\frac{q(1-1/r)}2+\frac{1+\log(r/q)}s .
\end{equation}
Take $s=d$ and set
\[
                        q=\frac{2\log(dr)}{d(1-1/r)}.
\]
When $\log r=o(d)$ and $d$ is sufficiently large we have
$0<q<1$ and $dq>\ee$. Thus $1+\log(r/q)<\log(dr)$
and the right side of \eqref{eq:criterion2} is strictly
negative. With $k=d,t=d-1$ in the partite host,
Theorem~\ref{thm:copies} gives the lower bound $r/q$.
This proves \eqref{eq:smallsharp} and finishes
\eqref{eq:partitefull} also for $r<d$. For the remaining
bounded pairs take a family with a common face.
\end{proof}

\subsection{Induced subgraphs of Hamming graphs}

The Hamming graph on $[n]^d$ joins pairs of words differing
in one coordinate. Every triangle lies on one line. Indeed
if two neighbors of a word differ from it at different
positions, then they differ from each other at both
positions. Thus the restriction $r=2$ gives exactly
the triangle-free induced subgraphs as the alphabet varies.
For comparison, Csajb\'ok, Mukkamala and Nagy \cite{CMN}
study the largest \emph{size} of a triangle-free induced
set in exact-distance Hamming graphs. Here the parameter
being maximized is chromatic and the distance is one.

\begin{cor}\label{cor:hamming}
For every fixed integer $g\ge3$, as $d\to\infty$ there
are induced subgraphs $G$ of Hamming graphs in dimension
$d$ with girth greater than $g$ and
\[
                  \cf(G)\ge(1/2-o(1))\frac{d}{\log d}.
\]
They can simultaneously have average degree $(1-o(1))d$.
Every triangle-free induced subgraph in dimension $d$
has $\ch(G)\le(1+o(1))d/\log d$.
\end{cor}
\begin{proof}
Use $r=2$ and incidence girth greater than $2g$ in
Theorem~\ref{thm:copies} with $q$ from the preceding proof.
Since a face has degree at most two, each edge in a simple
cycle of words uses a distinct face, giving a cycle of twice
the length in the incidence graph. The bound on fractional
chromatic number follows by taking $\eps\to0$ as $d$ grows.

For the degree estimate, write $m_i$ for the number of
faces of degree $i=0,1,2$. Then
$2m_2+m_1\ge 2(1-\eps)m$, implying
$m_2\ge(1-2\eps)m$. Each such face gives one distinct
adjacency. There are at most $2m/d$ blocks, so the average
degree is at least $(1-2\eps)d$. The upper estimate
follows from Proposition~\ref{prop:rook}.
\end{proof}

The alphabet is an essential part of the assertion. The full
graph on $[n]^d$ has a proper coloring by the sum of the
letters modulo $n$. Thus a lower bound tending to infinity
requires growing alphabets. In the construction at $r=2$
the graph may be viewed as points of a grid with at most two
points on each axis-parallel line. Its adjacency relation
contains all such pairs, even though all short cycles have
been excluded.

\subsection{An explicit comparison at degree two}

For unrestricted set systems at $r=2$ the maximum is
$d+1$, by the complete family on $d+1$ points. In the
partite model the loss of a logarithmic factor is necessary
and sufficient. In the first model one new point can be
inserted in place of any of $d$ old points. In the second
it has only one possible position. This accounts for the
different neighborhood bounds in Proposition~\ref{prop:rook}.
The counting argument shows that forbidding the resulting
large cliques does not reduce the answer by a larger order.

\section{Counting whole colorings}\label{sec:whole}

For a concrete counterexample to a proposed number of colors
it can be more efficient to count the ways of partitioning
the entire edge set. We return to the copies in
Section~\ref{sec:copies}. At full occupancy every face has
to receive $r$ different colors. The cost of that local
condition can be retained in the entropy estimate.

\begin{thm}\label{thm:palette}
Fix $s=\binom kt$, $r\ge2$ and an integer $K\ge r$.
If
\begin{equation}\label{eq:palette}
             \log\frac{(K)_r}{K^r}+\frac rs\log K<0 ,
\end{equation}
there are families in both models of
Section~\ref{sec:label} with maximum face degree at most $r$
whose line graphs cannot be colored with $K$ colors. The
incidence girth can exceed any fixed prescribed integer.
In fact a positive fraction of the blocks must be discarded
before such a coloring is possible.
\end{thm}

Here the blocks are $k$-sets and the faces are $t$-sets,
as in Theorem~\ref{thm:copies}. We first prove a pair of
entropy inequalities for the data at one face.

\subsection{Color distributions at a face}

For a random ordered list of $r$ distinct colors from $[K]$,
write $a_c$ for the probability of using $c$ anywhere in it.
Thus $\sum a_c=r$. Then
\begin{equation}\label{eq:localcolor}
        \Ent(\text{list})+\sum_c a_c\log a_c
                \le\log (K)_r+r\log(r/K).
\end{equation}
Indeed give an ordered list weight equal to the product of
its $a_c$ values. By \eqref{eq:entropy} it suffices that
the sum of the weights over all lists is at most
$(K)_r(r/K)^r$. To verify this, the sum is $r!$ times the
elementary symmetric polynomial of order $r$. Replacing any
two variables by their mean with their sum fixed never
decreases it. The contribution containing both has nonnegative
coefficient and all other terms together are unchanged. At a
maximizer on the compact simplex chosen to minimize the sum
of squares, no unequal pair is therefore possible. Colors
with zero marginal may be omitted in \eqref{eq:entropy}
or treated by a limit.

Allow now a special symbol $*$ at any position, possibly
repeated, with ordinary colors still distinct. Write $T$
for this ordered list, $a_c=\Prob(c\in T)$ for ordinary
colors, and $b=\Prob(*\in T)$. There is a bounded function
$\omega(b)$ depending on $K,r$, tending to zero as $b$
decreases to zero, such that
\begin{equation}\label{eq:localcolor2}
        \Ent(T)+\sum_c a_c\log a_c
        \le\log(K)_r+r\log(r/K)+\omega(b).
\end{equation}
For example, take the positive part of the maximum excess
over all laws with exceptional probability at most $b$.
Compactness and continuity, together with
\eqref{eq:localcolor}, prove the assertion. If the mean
of $b$ in any mixture tends to zero, the mean of
$\omega(b)$ also tends to zero. Split at the square root
of the mean and apply Markov's inequality to the larger
values.

\subsection{Partial colorings of a projected matching}

Keep the notation of Section~\ref{sec:copies} and mark a
matching $X$ of size $l$ in the copied host by assigning to
each edge a color in $[K]$ or the symbol $*$. Ordinary
colors must give projected matchings, while $*$ has no
restriction. We will bound the number of such marked
objects in which at most $\delta m$ edges receive $*$.
The fraction $1-p$ of holes and the positive parameter
$\delta$ will both tend to zero after $n\to\infty$.

First fix the counts of edges with each symbol. This costs
at most a factor $(l+1)^{K+1}$ in passing to the total
count. Write $q_c m$ for the number of copies in edges of
color $c$ and $q_*m$ for the number in edges marked $*$.
Thus
\[
              \sum_{c=1}^K q_c+q_*=rp_n,\qquad
                               0\le q_*\le s\delta .
\]
Below all constants can depend on $k,t,r,K$.
Let $Z_{\rm col}$ count the marked objects of this fixed
type. If the count is positive use the uniform law on
them. At face $v$ record the ordered list $T_v$ of colors
on the $r$ copies, using $*$ both for a hole and for a copy
in an edge marked $*$. At most
\[
                  \big(r(1-p_n)+q_*\big)m
\]
faces have any $*$, by counting exceptional copies. We
will also specify which of those copies are holes. The
cost of doing that is at most $rm H_2(p_n)$.

Expose the lists on the small random set of faces used
in Section~\ref{sec:copies}. Their alphabet now has size
at most $(K+1)^r$, so the entropy cost is still $o(m)$.
Let $\cF$ be the resulting information and put
$a_{vc}=\Prob(c\in T_v\mid\cF)$ for ordinary colors. By
the same chain rule,
\[
          \Ent((T_v)_v)
        \le o(m)+\sum_v \Ent(T_v\mid\cF).
\]
Inequality \eqref{eq:localcolor2} applied to the conditional
laws gives
\begin{align}
 \frac1m\left(\Ent((T_v)_v)+\sum_{v,c}\E a_{vc}\log a_{vc}\right)
 \le \log(K)_r+r\log(r/K)+o(1).
 \label{eq:colorbound}
\end{align}
From here through the proof of Theorem~\ref{thm:palette},
an $o(1)$ may be taken in the successive limits of large
$n$ and then $(1-p)+\delta\to0$. In \eqref{eq:colorbound}
the mean conditional probability of exception is at most
$r(1-p_n)+q_*$, so the asserted uniformity follows from
the mixture assertion after \eqref{eq:localcolor2}.

Given the lists and holes, the vertices for every matching
are specified. For each ordinary color use weights based on
$f_{c,v}=\max(a_{vc},\zeta)$, for fixed $0<\zeta<1$.
An ordinary color occupies at most one copy per face.
The proof of \eqref{eq:decor} for its indicator works with
the same exposed lists since they reveal that indicator,
and the martingale increment bound is still at most
$1/l_0$ with $l_0=\lfloor\sqrt n\rfloor$ steps available.
Thus \eqref{eq:coloredweight} holds for every ordinary
color. The same proof of \eqref{eq:twoent} bounds the
conditional entropy for color $c$ by
\begin{equation}\label{eq:eachcolor}
 \sum_v \E a_{vc}\log a_{vc}+m\zeta/\ee+
         \frac{mq_c}{s}\big(\log(D/q_c)-(s-1)\big)+o_n(m).
\end{equation}
Here $o_n(m)$ is uniform for all types at fixed $\zeta$.
Indeed, for $q_c>0$ the relative error inside the integral
is controlled by the averaged weight error and by
$O(q_c\lambda\zeta^{-s}/D)$, both uniformly small. At
$q_c=0$ the matching needs no information and the term with
$q_c$ is interpreted continuously.

For the matching marked $*$ we can simply use the
perfect matching bound on its $mq_*$ specified vertices
with maximum degree $D^*=r^{s-1}D$ and pair degree at most
$r^{s-2}\lambda$. This gives at most
\[
              \frac{mq_*}{s}\big(\log D^*-(s-1)+o_n(1)\big)
\]
for its conditional entropy. It is important to keep
$q_*\log D$ here even if only a few edges are discarded.

\subsection{The exponent and its sign}

Add the last estimates by the chain rule. Conditioning on
the extra independent label choices is allowed just as in
Section~\ref{sec:copies}. The logarithmic marginals in
\eqref{eq:eachcolor} combine with the list entropy in
\eqref{eq:colorbound}. We get
\begin{align*}
 \frac{\log Z_{\rm col}}{m}
  &\le \log(K)_r+r\log(r/K)+rH_2(p_n)+K\zeta/\ee\\
  &\quad+\frac{rp_n}s(\log D-(s-1))
        -\frac1s\sum_{c=1}^K q_c\log q_c
        +\frac{q_*}s(s-1)\log r+o(1).
\end{align*}
Concavity gives
$-\sum q_c\log q_c\le (rp_n-q_*)\log(K/(rp_n-q_*))$
with continuous interpretation at zero. Subtract the
expression for $m^{-1}\log N_l^*$ from
Section~\ref{sec:copies}. Again the $\log D$ terms cancel
exactly. Let $n$ tend to infinity, then let $\zeta$ and
$(1-p)+\delta$ decrease to zero. The upper limit of the
difference is bounded by
\begin{align*}
    \log(K)_r+r\log(r/K)+\frac rs\log(K/r)
                       -\frac{r(s-1)}s\log r
            &=\log\frac{(K)_r}{K^r}+\frac rs\log K .
\end{align*}
The type factor has logarithm $o(m)$. This proves the
same upper estimate for all the indicated partial colorings
together.

\begin{proof}[Proof of Theorem~\ref{thm:palette}]
Choose $p<1$ sufficiently close to one and $\delta>0$
sufficiently small that the difference above is negative
by a fixed amount for large $n$. A uniform $X$ then has
probability exponentially small in $m$ of admitting even
a partial coloring with at most $\delta m$ discarded edges.
By the short-cycle count in Section~\ref{sec:copies} we can
simultaneously require fewer than $\delta m/2$ cycles up to
the larger of the prescribed girth and four. Remove at most
$\delta m/2$ edges to break them. Further removal of at
most $\delta m/2$ edges cannot permit a coloring, since
it would give one of the forbidden partial colorings before
removal. The remaining family has at most $rm/s$ blocks.
Thus an additional fraction at least $\delta s/(2r)$
must be discarded.
\end{proof}

\subsection{Concrete counterexamples in small uniformities}

The estimates give counterexamples already with fixed small
parameters, without calculating any graph by search.

\begin{cor}\label{cor:concrete}
The following assertions hold even in partite systems of
arbitrarily large prescribed incidence girth.
\begin{enumerate}
\item For every $d\ge6$ and $r=7(d-1)$, more than $r+d-1$
colors can be required. In particular $F(6,35)\ge41$.
\item For every $d\ge7$ and $r=20(d-1)$ even the fractional
chromatic number can exceed $r+d-1$.
\end{enumerate}
\end{cor}
\begin{proof}
For part 1 put $K=8(d-1)$ and consider the increasing
function $-\log(1-x)$ on $[0,1)$. The right endpoint sum
on $[0,(r-1)/K]$ gives
\[
          -\frac dr\log\frac{(K)_r}{K^r}
          \ge d\frac{r-1}{r}\vphi((r-1)/K)
          \ge d\,\frac{34}{35}\vphi(17/20).
\]
Since $\log(20/3)<2$ we have
$\vphi(17/20)>1-6/17=11/17$. The right side exceeds
$22d/35$, which is larger than $\log(8(d-1))$ for $d\ge6$.
At six use $\log40<15/4<132/35$ and thereafter compare
derivatives. These elementary logarithm bounds follow from
$\ee>27/10$ and
$\exp(3/4)>1+3/4+(3/4)^2/2+(3/4)^3/6$.
Apply Theorem~\ref{thm:palette}.

For part 2 put $q=20/21$ and $s=d$. The exact sign test
from \eqref{eq:omega}, using
$H_2(x)/x=\log(1/x)+1-\vphi(x)$, is
\begin{equation}\label{eq:sign}
 d\vphi(20/21)>1+\log(21(d-1))
                      +(d-1)\vphi(1/(21(d-1))).
\end{equation}
Since $\vphi(x)\le x/(2(1-x))$, the last term is at
most $1/40$. Also $\log21<31/10$ and $\log126<49/10$.
For instance $\ee>27/10$, $\exp(1/10)>11/10$ and
$\exp(9/10)>1+9/10+(9/10)^2/2+(9/10)^3/6$
give both bounds by multiplication. Thus the left side
is greater than $169d/200$. To check the close endpoint
at $d=7$ use the slightly stronger $\log126<39/8$,
which follows from $\ee>271/100$ and the first five terms
of the exponential series at $7/8$. These bounds on $\ee$
follow by summing through $1/5!$. At seven,
$7\cdot169/200>1+39/8+1/40$. The linear lower estimate
increases faster than $1+\log(21(d-1))+1/40$, proving
\eqref{eq:sign}. By continuity the sign persists for
a slightly smaller $q$. Apply Theorem~\ref{thm:copies}
and take the loss in the block count sufficiently small.
\end{proof}

\section{Blocks with higher codimension constraints}\label{sec:higher}

The use of $t$-faces in the counting argument also gives a
coloring theorem in which the parameter replacing $d$ is the
number of faces per block. For $1\le t<k$ put $s=\binom kt$.
Consider families of distinct $k$-sets with the following
two restrictions.
\begin{enumerate}
\item Every $t$-set belongs to at most $r$ blocks.
\item Any two blocks intersect in at most $t$ points.
\end{enumerate}
Require blocks meeting in $t$ points to have different colors.
The second restriction ensures linearity of the auxiliary
hypergraph. We can strengthen it by prescribing incidence
girth, now using the incidences between $t$-sets and blocks.

\begin{thm}\label{thm:higher}
For any $g\ge6$ impose also incidence girth greater than
$g$. Uniformly for $1\le t<k$ and $r\ge2$, the extremal
fractional, ordinary and list chromatic numbers are all of
order
\[
                       r+\frac{sr}{\log(sr)}
                         \qquad\left(s=\binom kt\right)
\]
with absolute constants. The lower estimates hold also in
$k$-partite families. If $s\to\infty$ and $\log r=o(s)$,
the fractional lower bound is at least
$(1-o(1))s(r-1)/(2\log(sr))$. The estimates for
$\log r/s$ tending to a positive limit or to infinity in
Theorem~\ref{main:scale} hold with $s$ in place of $d$.
\end{thm}

\begin{proof}
In the line graph of the auxiliary hypergraph, the
neighbors of an edge $e$ split into $s$ cliques,
one for each vertex of $e$. Their sizes are at most $r-1$.
If two neighbors through different vertices meet, the three
edges give an incidence cycle of length six. Thus there are
no edges between the cliques. The neighborhood average degree
is at most $r-2$, and Lemma~\ref{lem:hp} gives the upper
estimate $(1+o(1))s(r-1)/\log s$ as $s\to\infty$.
For $r\le s$ this suffices. For $r\ge s$ combine with
Proposition~\ref{prop:explicit} exactly as in
Section~\ref{sec:consequences}, using linearity. For bounded
$s$ the greedy bound suffices for the order statement.

For the lower bound take the partite model of
\eqref{eq:partite}. Two different projected blocks with
intersection larger than $t$ would have two common faces
and give a four-cycle. The girth deletion eliminates them.
Apply \eqref{eq:criterion2} with
$q=2\log(sr)/(s(1-1/r))$ when $\log r=o(s)$.
The other lower estimates follow from
Theorem~\ref{thm:sample} with $s$ in place of $d$ and from
the common $t$-set example, taking all remaining points
distinct across blocks. The order estimate follows by the
same division at $\log(sr)=s/2$ for $r\ge s$.
\end{proof}

In terms of words, the lower examples have minimum Hamming
distance at least $k-t$. All pairs at distance exactly
$k-t$ must be assigned different colors. Every line in the
case $k-t=1$ becomes a class of words with $t$ prescribed
positions in the general formulation. The girth hypothesis
is about incidences with these classes. It allows the
chromatic and fractional problems to be compared without
large cliques arising from different shared faces.

\subsection{Linear hypergraphs with a girth constraint}

Taking $t=1$ gives the following consequence independently
of face systems. For any $s,r\ge2$ consider all linear
$s$-uniform hypergraphs of maximum degree at most $r$
and incidence girth greater than $g\ge6$. The largest
list chromatic index and the supremum fractional chromatic
index have the same order $r+sr/\log(sr)$. The conclusion
persists when the hypergraph is required to be $s$-partite.
At fixed $r=2$ the associated line graphs have maximum
degree at most $s$, so this order agrees with the scale
for triangle-free graphs. Section~\ref{sec:partite}
obtained such examples under the additional requirement of
an induced embedding into a Hamming graph of dimension $s$.

\subsection{The remaining gap in the estimates}

Three issues are left open by these results. The first is
the exact leading factor at $r=d$. Even for partite systems
the fractional lower estimate and the list upper estimate
differ by a factor of four. A count of all proper colorings
gives more information than a count of one class for some
fixed parameters, but its first moment still leaves a gap
in this regime.

The second issue is the behavior of unrestricted families
when $r$ grows slowly compared with $d$. The complete family
on $d+1$ points and the partite examples together give, for
$2\le r\le d$, a lower bound of order
$d+dr/\log d$. The neighborhood argument gives an upper
bound of order $dr/\log(r+1)$ in the same range. The
estimates can be far apart, for example at $r$ of order
$\log d$. The obstruction to simply applying the partite
argument is the clique of neighbors with a common added
point.

Finally one can ask for the first uniformity at which
Rosenfeld's inequality fails. The construction in
Corollary~\ref{cor:concrete} establishes failure at six.
The counting argument needs a large ground set even there.
Small explicit families and the behavior at uniformities
three through five would give different information about
the question.

\end{document}